\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={A uniform Arakelov bound for semistable fibrations}}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Mod}{Mod}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{A uniform Arakelov bound for semistable fibrations}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip

\begin{abstract}
Let~$f:X\to B$ be a non-isotrivial relatively minimal semistable fibration of curves of genus~$g\ge2$
over the complex numbers, with smooth projective total space and base. Write~$s$ for the number of
singular fibres and~$\omega_f$ for the relative dualizing line bundle. We prove that the
speed~$L_f=2\deg(f_*\omega_f)/(2g(B)-2+s)$ satisfies~$6L_f<5g+1$. Thus the limit superior of~$L_f/g$ is
at most~$5/6$ as the genus tends to infinity, answering the normalized form of Bieri's question. We
count mixed products across the last birational step of the Harder--Narasimhan filtration and use a
self-intersection bound for branch sections of double covers. For~$g\equiv1\pmod3$ the bound is the
exact supremum for a class of filtered canonical rings, even with product and degree constraints in
every power. For cyclic triple covers of the line we prove~$L_f\le4(g+2)/9$ and attain equality in
every genus~$g\equiv4\pmod6$. The optimal asymptotic coefficient in this class is therefore~$4/9$. A
correction for separating nodes is sharp in every even genus.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Arakelov inequality bounds the degree of the Hodge bundle in terms of the fibre genus and the
logarithmic degree of the base. We show that the relative deficit from this bound stays uniformly
positive as the genus grows.

Let~$f:X\to B$ be a flat surjective morphism from a smooth connected complex projective surface to a
smooth connected projective curve of genus~$b$. Its fibres~$X_t=f^{-1}(t)$, for~$t\in B$, are connected
curves of arithmetic genus~$g\ge2$. We assume that~$f$ is semistable, so the fibres are reduced with at
most ordinary nodes, and relatively minimal, so no fibre contains a smooth rational curve of
self-intersection~$-1$. We assume non-isotriviality, meaning that the smooth fibres vary in isomorphism
class.

Let~$D=\{t\in B:X_t\text{ is singular}\}$, viewed also as a reduced divisor, and put~$s=|D|$.
Write~$\omega_f=\omega_X\otimes f^*\omega_B^{-1}$ for the relative dualizing line bundle
and~$K_{X/B}=K_X-f^*K_B$ for its divisor class, where~$K_X,K_B$ are canonical divisors. Define the
Hodge bundle~$E$, its degree~$\lambda$, and the logarithmic degree~$d$ by
\begin{equation*}
 E=f_*\omega_f,\qquad \lambda=\deg E,\qquad
 d=\deg\Omega^1_B(\log D)=2b-2+s\,.
\end{equation*}
We write~$h^j=\dim H^j$ for cohomology dimensions. Cohomology and base change give~$\rk E=g$, since
duality on each connected reduced nodal fibre gives~$h^0(X_t,\omega_{X_t})=g$. Fujita's semipositivity
theorem~\cite[(0.6)]{Fujita} and Tan's strict Arakelov inequality~\cite[Theorem~2]{Tan} give~$0\le
2\lambda<g d$, in particular~$d>0$. Following Bieri~\cite[\S1]{Bieri}, we call~$L_f=2\lambda/d$ the
\emph{speed} of~$f$.

Bieri asked whether semistable fibrations can approach Arakelov equality~\cite[p.~1874]{Bieri}. We
consider the normalized version of his question, namely whether~$L_f/g$ can tend to one along a
sequence of such fibrations. The following theorem rules this out even when the base and the singular
values vary.

\begin{theorem}\label{thm:speed}
For every non-isotrivial relatively minimal semistable fibration~$f:X\to B$ as above, of fibre
genus~$g\ge2$,
\begin{equation}\label{eq:main}
 L_f=\frac{2\deg f_*\omega_f}{2g(B)-2+s}<\frac{5g+1}{6}\,.
\end{equation}
\end{theorem}

\newpage
\begin{corollary}\label{cor:limit}
For any sequence~$(f_m)_{m\ge1}$ of such fibrations whose fibre genera~$g_m$ tend to infinity,
\begin{equation*}
 \limsup_{m\to\infty}\frac{L_{f_m}}{g_m}\le\frac56\,.
\end{equation*}
For every such fibration of any genus~$g\ge2$ one has~$L_f/g<8/9$.
\end{corollary}

Section~\ref{sec:end} proves both statements. We now turn to cyclic triple covers of the line.

Call a node \emph{separating} if normalizing its fibre at that node alone disconnects the fibre.
Let~$s_f$ be the number of such nodes on~$X$, counting every node in a chain. In particular~$s_f$
counts nodes, whereas~$s$ counts singular fibres.

\begin{theorem}\label{thm:triple}
Under the hypotheses of Theorem~\ref{thm:speed}, suppose that the geometric generic fibre admits a
cyclic cover of degree three onto a projective line. Then
\begin{equation}\label{eq:triple}
 9\lambda+6s_f\le2(g+2)d,\qquad
 L_f\le\frac{4(g+2)}9-\frac{4s_f}{3d}.
\end{equation}
For each integer~$k\ge1$, the maximum of~$L_f$ in this class in genus~$g=6k-2$ is~$4(g+2)/9$. Thus the
largest possible limit superior of~$L_f/g$ as~$g\to\infty$ in this class is~$4/9$. In every even
genus~$g\ge2$ equality in~\eqref{eq:triple} also occurs with~$s_f>0$, so the coefficient~$6$ cannot be
increased with the right side fixed.
\end{theorem}

\paragraph{Comparison with earlier bounds.}
Let~$\eta$ be the generic point of~$B$, put~$K_0=\C(B)$ and fix an algebraic closure~$k$ of~$K_0$. The
generic fibre~$X_\eta$ is smooth by generic smoothness. Since the closed fibres are connected and
reduced, cohomology and base change give~$f_*\OO_X=\OO_B$. Thus~$F=X_\eta\times_{K_0}k$
has~$H^0(F,\OO_F)=k$ and is a smooth connected curve. We call the general fibre hyperelliptic if~$F$
admits a degree-two map to a projective line.

Bieri obtained bounds for smooth families, for families with~$s/d$ bounded below by a positive
constant, and for nonhyperelliptic general fibre~\cite[Proposition~1.1 and Theorems~1.2--1.3]{Bieri}.
In the last case his bound for~$g\ge13$ is~$L_f<g-1$. For~$g\ge3$ and~$\lambda>0$,
Bieri~\cite[Proposition~3.5]{Bieri} gives~$K_{X/B}^2/\lambda\ge9(g-1)/(2g+1)$ if $X_\eta$ admits no
degree-two map to another curve. When~$s>0$, combining this with~$K_{X/B}^2<(2g-2)d$
gives~$L_f<(8g+4)/9$. This comparison leaves open the case of double covers of curves of small genus.

The earlier bounds of Xing~\cite[Theorems~A and B]{Xing} are~$L_f\le(g+1)/2$ for hyperelliptic general
fibre and~$L_f<g-1/3$ in general. The general estimate excludes convergence to equality at fixed genus,
but its normalized upper bound tends to one. Theorem~\ref{thm:speed} gives a deficit~$g-L_f>(g-1)/6$
growing linearly with~$g$. Section~\ref{sec:complete} proves both earlier bounds anew, including the
separating-node correction in the hyperelliptic case. In particular, the hyperelliptic bound rules out
the speeds asserted in~\cite[Theorem~1.4 of the preprint]{Bieri} under the hypotheses above. See also
the analysis of those examples in~\cite[\S10]{Xing}.

\paragraph{Mixed products.}
We use the quadratic multiplication method of Lu and Zuo~\cite[\S2.2 of the 2015 version]{LZ} and the
subbundle Arakelov inequality of Lu, Yang and Zuo~\cite[Theorem~1.3]{LYZ}. A birational system of~$r$
canonical sections gives at least~$3r-3$ independent quadratic products. A system composed with a
covering may give only~$2r-1$. For instance, the powers~$1,w,\ldots,w^{r-1}$ of a nonconstant
function~$w$ span a space whose square has dimension exactly~$2r-1$.

Section~\ref{sec:rank} places each product in the bicanonical filtration at a slope determined by the
sum of the slopes of its factors. In Section~\ref{sec:mixed} we pair sections from different steps. As
the slope threshold increases, the canonical systems decrease. Once they cease to be birational, their
ratios belong to a common proper subfield of the function field. Above the last birational threshold,
mixed products outside this subfield contribute dimensions missed by squares. Below the threshold,
multiplication by the largest nonbirational system detects increases in rank as the threshold
decreases. We integrate the two estimates together. Measuring each unit of rank separately gives the
correction in Proposition~\ref{prop:balance}. In genera three through six we instead filter the kernel
of quadratic multiplication.

For a quadratic extension we use the genus of the quotient in the rank of the square. If the quotient
genus~$h$ is less than~$(g-1)/3$, we instead use~$L_f\le(g+1)/2+h$ from Proposition~\ref{prop:cover},
proved using the marked-section estimate in Section~\ref{sec:mark}.

Section~\ref{sec:model} proves that the bound in Theorem~\ref{thm:speed} is the exact supremum in each
genus~$g=3n-2$,~$n\ge2$, for the filtered systems of Proposition~\ref{prop:model}. Two weights on the
canonical space of a cyclic triple cover suffice, even with the multiplication and degree conditions in
every power. To prove Theorem~\ref{thm:triple}, we use the variation of the branch points. Fedorchuk's
weighted pullback formulas~\cite[Proposition~3.1]{Fed} recover the separating-node term and reduce the
estimate to the cotangent lines of the marks. This extends the equal-weight inequality for marked maps
in~\cite[Corollary~3.1]{Xing} to fibrations with arbitrary nonzero local monodromies of order three.
Section~\ref{sec:equality} realizes both sharpness statements using the same two sets of branch points
with different weights.

\section{Quadratic products and Harder--Narasimhan slopes}\label{sec:rank}

We write~$\PP(A)$ for the space of lines in a vector space~$A$, and~$A^\vee$ for the dual of~$A$. For
subspaces~$U\subset H^0(F,L_1)$ and~$V\subset H^0(F,L_2)$ on a smooth curve, put
\begin{equation*}
 UV=\im\bigl(U\otimes V\longrightarrow H^0(F,L_1\otimes L_2)\bigr),
 \qquad V^2=VV,\qquad q(V)=\dim V^2.
\end{equation*}
We also use this product notation for the linear span of products of rational functions. A nonzero
system~$V$ is \emph{birational} if the map to~$\PP(V^\vee)$ obtained after removing the fixed divisor
is birational onto its image. A one-dimensional system gives a constant map.

We give the product estimate of Lu and Zuo~\cite[2015 version, Lemmas~2.5--2.6]{LZ} in a form that
retains the genus of the image. This genus matters when the map has degree two.

\begin{lemma}\label{lem:rank}
Let~$F$ be a smooth connected projective curve of genus~$g\ge2$ over an algebraically closed field of
characteristic zero. Let~$V\subset H^0(F,\omega_F)$ have dimension~$r\ge1$. Then~$q(V)\ge2r-1$.
For~$r\ge2$ let~$m$ be the degree of its map onto the image and~$h$ the genus of the normalization of
the image. Then
\begin{equation*}
 m(r-1)\le2g-2,\qquad q(V)\ge2r-1+\min\{r-2,h\}\,.
\end{equation*}
In particular~$q(V)\ge3r-3$ for a birational system. If~$3r>2g+1$ and~$V$ is not birational, then~$m=2$
and~$h\le g-r<(g-1)/3$.
\end{lemma}

\begin{proof}
Two nonzero spaces of sections of line bundles on a smooth curve, of dimensions~$r$ and~$s$, have a
product space of dimension at least~$r+s-1$. Indeed at a point choose bases with strictly increasing
vanishing orders~$a_1<\cdots<a_r$ and~$b_1<\cdots<b_s$ by the filtration by order of vanishing. There
are~$r+s-1$ independent products, with orders
\begin{equation*}
 a_1+b_1<\cdots<a_r+b_1<a_r+b_2<\cdots<a_r+b_s\,.
\end{equation*}
In particular~$q(V)\ge2r-1$. The argument also works for rational functions by taking orders away from
their poles.

We will use Clifford's inequality in the following form. If a line bundle~$M$ on a smooth curve of
genus~$j$ has~$h^0(M)\ge r$ and~$h^1(M)>0$, then~$\deg M\ge2r-2$. Indeed the product estimate applied
to~$H^0(M)$ and~$H^0(\omega\otimes M^{-1})$, where~$\omega$ denotes the canonical bundle,
gives~$h^0(M)+h^1(M)-1\le j$ by duality. Riemann--Roch gives the claim.

The case~$r=1$ is settled, so assume~$r\ge2$. Let~$Z$ be the common zero divisor of~$V$, with
multiplicity at each point equal to the minimum order of a nonzero section in~$V$.
Set~$A=\omega_F(-Z)$. Removing~$Z$ does not change the product dimension, since multiplication by the
fixed divisor section for~$2Z$ is injective. Write~$\Gamma\subset\PP(V^\vee)$ for the image curve,~$G$
for its normalization,~$m$ for the degree of~$F\to G$ and~$H$ for the pullback of~$\OO_\Gamma(1)$
to~$G$. Put~$e=\deg H$. The linear forms remain independent on~$G$, and~$A$ is the pullback of~$H$
to~$F$. Thus~$h^0(H)\ge r$ and
\begin{equation*}
 r-1\le e,\qquad me=\deg A\le2g-2\,.
\end{equation*}
The first inequality follows by imposing vanishing at~$e+1$ distinct points. Thus~$m\ge3$ would
imply~$3r\le2g+1$.

By Clifford's inequality if~$h^1(H)>0$, and by Riemann--Roch otherwise,
\begin{equation*}
 e\ge\min\{2r-2,r+h-1\}\,.
\end{equation*}
We claim that~$q(V)\ge r+\min\{e,2r-3\}$. For~$r=2$ this follows from~$q(V)\ge3$. Assume~$r\ge3$.
Products can be computed on~$G$ since pullback to~$F$ is injective on sections. A general hyperplane
cuts~$\Gamma$ in~$e$ points in linear general position in that hyperplane. Indeed the points span the
hyperplane, since any second linear form vanishing there would cut the same divisor on~$G$ and hence be
proportional to the first by nondegeneracy. Over the field of the generic hyperplane the Galois group
acts as the full symmetric group on the section by~\cite[Proposition~1.1]{Kadets}, applicable to an
integral nondegenerate curve in characteristic zero. Thus every subset of~$r-1$ points is independent
once one such subset is. This persists on an open set, since dependence is closed on the finite cover
ordering the points of a transverse section.

Choose~$\min\{e,2r-3\}$ of the points. For any chosen point, divide the others into two groups of at
most~$r-2$ points each. Within the cutting hyperplane each group lies on a hyperplane missing the
chosen point. The product of the two equations separates that point from all others in the selection.
Lifting to the ambient space gives independent evaluations of quadrics at the selected points.
Multiples of the cutting form by all linear forms contribute another~$r$ independent products in the
kernel of evaluation. Together with the lower bound for~$e$ this proves the product estimate. For~$m=1$
we have~$h=g\ge r$.

Suppose finally that~$m>1$ and~$3r>2g+1$. Then~$m=2$ and~$e\le g-1<2r-2$, so~$h^1(H)=0$ by Clifford's
inequality. Riemann--Roch gives~$r\le e+1-h\le g-h$. Together with~$3r>2g+1$ this proves the genus
estimate.
\end{proof}

\paragraph{Base change at the singular values.}
Return to the fibration of Section~\ref{sec:intro}. Let~$\rho:B'\to B$ be a finite map of
degree~$\ell_0$ from a smooth connected projective curve, unramified off~$D$.
Put~$D'=(\rho^{-1}D)_{\mathrm{red}}$. The minimal resolution~$f':X'\to B'$ of the base change is
relatively minimal and semistable, with singular values~$D'$. Writing primes for its invariants, we have
\begin{equation*}
 d'=\ell_0 d,\qquad E'=\rho^*E,\qquad \lambda'=\ell_0\lambda,\qquad L_{f'}=L_f.
\end{equation*}
The first equality is Riemann--Hurwitz. At a node the base change of index~$e$ gives~$xy=z^e$ as
in~\cite[Example~55.14.1]{Stacks}. The base change is normal and Gorenstein, being locally a
hypersurface with at most isolated singularities. Its resolution inserts a chain of~$e-1$ rational
curves of square~$-2$ in a reduced nodal fibre. In fact, blowing up the origin for~$e\ge2$ gives smooth
outer charts with base coordinate a product of two coordinates and a middle chart~$x'y'=z^{e-2}$.
Iteration gives the chain, with the last middle chart smooth for exponent zero or one. Each inserted
component meets the rest twice, giving its square. The resolution is crepant since the canonical
divisor has intersection zero with every inserted component by adjunction and their intersection matrix
is negative definite.

The relative dualizing line bundle commutes with nodal base change and pulls back under this crepant
resolution. On a fibre component with normalization of genus~$j$ and~$v$ branches at nodes its degree
is~$2j-2+v$. Indeed the generator at~$xy=0$ restricts to~$dx/x$ and~$-dy/y$ on the branches. These
degrees are nonnegative on~$X$, since a rational component with exactly one branch would have
square~$-1$ by intersection with the whole fibre. They remain nonnegative on~$X'$, which proves
relative minimality. The resolution thus pushes its structure sheaf forward to the structure sheaf. The
projection formula and flat base change give the asserted Hodge bundle identity.

\paragraph{Slope bounds.}
A subbundle will always have locally free quotient. For a nonzero vector bundle~$A$ on~$B$
let~$\mu(A)=\deg A/\rk A$, and write~$\mu_{\max}(A)$ and~$\mu_{\min}(A)$ for the largest slope of a
nonzero subbundle and the smallest slope of a nonzero quotient bundle. The bundle~$A$ is semistable
if~$\mu_{\max}(A)=\mu(A)$. Write the Harder--Narasimhan filtration of~$E$ as
\begin{equation*}
 0=E_0\subset E_1\subset\cdots\subset E_\ell=E,\qquad
 \mu_i=\mu(E_i/E_{i-1})\quad(1\le i\le\ell)\,.
\end{equation*}
This is the unique filtration by subbundles with semistable quotients of strictly decreasing
slopes~\cite[\S3, pp.~7--8 of the preprint]{Bieri}. In particular~$\mu_{\min}(E_i)=\mu_i$. We use
\begin{equation}\label{eq:inputs}
 0\le\mu_{\min}(E)=\mu_\ell\le\mu_1=\mu_{\max}(E)\le d/2\,.
\end{equation}
The lower bound follows from Fujita's semipositivity theorem~\cite[Main Theorem~(0.6)]{Fujita}. Our
surface is projective, hence K\"ahler, with connected fibres. The nef tautological line on the
projective bundle of quotients of~$E$ restricts to that of every quotient bundle, whose degree is its
tautological top self-intersection.

For the upper bound we use Lu, Yang and Zuo~\cite[Theorem~1.3, (1.1)]{LYZ} with fibre dimension and
canonical power both equal to one. We explain how to arrange simple normal crossings even if a
component has a self-node. If~$s\ge2$, take an~$s$-th root of~$\OO_B(D)$, which exists by divisibility
of~$\operatorname{Pic}^0(B)$ after subtracting~$s$ times a point. Taking the~$s$-th root of the
defining section gives a connected cyclic cover, totally ramified at every point of~$D$ and unramified
elsewhere. If~$s=1$, then~$b\ge1$. First take a connected \'etale double cover given by a nontrivial
two-torsion line bundle and apply the construction to the two inverse images. In either case the
inserted chains separate the two branches of each self-node on the strict transform. For~$s=0$ no
change is needed.

On the resulting family the boundary has simple normal crossings, and a rational base has at least
three singular values since~$d'>0$. The cited inequality gives~$2\deg(\rho^*A)\le d'\rk A$ for each
nonzero subbundle~$A\subseteq E$. Dividing by~$\ell_0$ and taking~$A=E_1$ gives~$2\mu_1\le d$.

For any bundle~$A$ on~$B$, write~$A_{\bar\eta}=A_\eta\otimes_{K_0} k$. In
particular~$E_{\bar\eta}=H^0(F,\omega_F)$.

\paragraph{Degrees of direct images.}
Write~$W_m=f_*\omega_f^{\otimes m}$ for~$m\ge1$, so~$W_1=E$. Put~$W=W_2$ and~$\kappa=K_{X/B}^2$. We
give the degree calculation used in~\cite[Proposition~9.1]{Xing} for all powers. We denote coherent
Euler characteristic by~$\chi$.

\begin{lemma}\label{lem:degree}
For every integer~$m\ge2$ one has
\begin{equation}\label{eq:degree}
 R^1f_*\omega_f^{\otimes m}=0,\qquad \rk W_m=(2m-1)(g-1),\qquad
 \deg W_m=\lambda+\binom m2\kappa.
\end{equation}
\end{lemma}

\begin{proof}
On any fibre~$T$, the component degrees of~$\omega_T$ are nonnegative by the calculation above and sum
to~$2g-2>0$.

Any section of~$\omega_T^{1-m}$ vanishes on all components of positive dualizing degree. On an adjacent
component of degree zero its pullback has a zero and therefore vanishes identically. Connectedness
gives~$H^0(T,\omega_T^{1-m})=0$. Duality now gives~$H^1(T,\omega_T^{\otimes m})=0$. By Riemann--Roch we
have~\mbox{$h^0(T,\omega_T^{\otimes m})=(2m-1)(g-1)$}. Cohomology and base change prove the first two
assertions and identify the fibres of~$W_m$.

Put~$t=(g-1)(b-1)$. By connectedness and relative duality,~$f_*\OO_X=\OO_B$ and~$R^1f_*\OO_X=E^\vee$.
Leray and Riemann--Roch on~$B$ give
\begin{equation}\label{eq:chi}
 \chi(\OO_X)=\chi(\OO_B)-\chi(E^\vee)=(1-b)-\bigl(g(1-b)-\lambda\bigr)=t+\lambda\,.
\end{equation}
Since~$K_{X/B}\cdot f^*K_B=(2g-2)(2b-2)=4t$, the surface Riemann--Roch formula now yields
\begin{align*}
  \deg W_m-(2m-1)t&=\chi(W_m)=\chi(\omega_f^{\otimes m})\\
  &=\chi(\OO_X)+\tfrac{m}{2}K_{X/B}\cdot(mK_{X/B}-K_X)\\
  &=t+\lambda+\tbinom m2\kappa-2mt.
\end{align*}
Cancelling the terms in~$t$ proves the degree identity.
\end{proof}

When~$D\ne\varnothing$, Tan's strict canonical class inequality~\cite[Lemma~3.1, (3)]{Tan} for
relatively minimal semistable fibrations gives
\begin{equation}\label{eq:tan}
 \kappa<(2g-2)d\,.
\end{equation}

For any bundle~$A$ with Harder--Narasimhan steps~$0=A_0\subset\cdots\subset A_\ell=A$ and~$v\in\mathbb
R$, let~$A_{\ge v}=A_j$, where~$j$ is the number of successive quotients of slope at least~$v$. Define
\begin{equation}\label{eq:levels}
 y=\frac{2\mu_1}{d}\in[0,1],\quad V_t=(E_{\ge td/2})_{\bar\eta},\quad
 r_t=\dim_k V_t,\quad Q_t=\rk W_{\ge td}\quad (0\le t\le y).
\end{equation}
In particular~$V_0=H^0(F,\omega_F)$. All integrals below are integrals of step functions. The use of
closed thresholds specifies the spaces even at jumps.

\begin{proposition}\label{prop:rankroute}
In the notation of~\eqref{eq:levels}, for all~$v,t\in[0,y]$ we have
\begin{equation}\label{eq:mixed}
 V_vV_t\subseteq(W_{\ge(v+t)d/2})_{\bar\eta},\qquad
 Q_{(v+t)/2}\ge\dim_k(V_vV_t).
\end{equation}
If~$D\ne\varnothing$ and~$q(V_0)=3g-3$, then
\begin{equation}\label{eq:integrals}
 L_f=\int_0^y r_t\,dt,\qquad
 2\int_0^y Q_t\,dt\le\frac{2\deg W}{d}<L_f+4g-4\,.
\end{equation}
\end{proposition}

\begin{proof}
By the tensor product slope formula over a complex curve, applied to the dual
bundles~\cite[Theorem~1.7]{BC},
\begin{equation*}
 \mu_{\min}(E_{\ge vd/2}\otimes E_{\ge td/2})
 =\mu_{\min}(E_{\ge vd/2})+\mu_{\min}(E_{\ge td/2})\ge (v+t)d/2\,.
\end{equation*}
Put~$w=(v+t)d/2$. The composite of multiplication with projection to~$W/W_{\ge w}$ vanishes. Otherwise
its image, torsion-free on the smooth base, would be a quotient bundle of the tensor product of slope
at least~$w$, yet a subsheaf of a bundle of maximum slope strictly less than~$w$. Saturating the image
can only increase its degree. This proves~\eqref{eq:mixed}, including the containment for sums of
products at the same threshold.

Under the additional hypotheses, taking~$v=t=0$ gives~$W_{\ge0}=W$ by Lemma~\ref{lem:degree} since the
subbundle has full rank. For a bundle~$A$ of nonnegative minimum slope, each successive quotient of
rank~$m$ and slope~$\nu$ contributes~$m$ to~$\rk A_{\ge w}$ for~$0\le w\le\nu$. Its integral
contribution is~$m\nu$, whence
\begin{equation*}
 \int_0^\infty\rk A_{\ge w}\,dw=\deg A\,.
\end{equation*}
For~$E$ the integrand vanishes above~$yd/2$. For~$W$ we discard the part above~$yd$. A change of
variables followed by~\eqref{eq:degree} and~\eqref{eq:tan} proves~\eqref{eq:integrals}.
\end{proof}

The same argument applies to all canonical powers. For real~$\alpha$ put~$\mathcal
F_m^\alpha=((W_m)_{\ge\alpha d/2})_{\bar\eta}$. The tensor product formula and the vanishing of maps to
the quotient of smaller slopes give
\begin{equation}\label{eq:allproducts}
 \mathcal F_i^\alpha\mathcal F_j^\beta\subseteq\mathcal F_{i+j}^{\alpha+\beta}
 \qquad(i,j\ge1,\ \alpha,\beta\in\mathbb R).
\end{equation}
Here the weight of a product is measured by the sum of the input weights, so~$\dim_k\mathcal
F_2^{2t}=Q_t$. Write~$j_m=2\deg W_m/d$ for the sum of all normalized slopes counted with ranks. If
products of canonical sections span~$(W_m)_{\bar\eta}$, then~$\mathcal F_m^0=(W_m)_{\bar\eta}$
and~$j_m=\int_0^\infty\dim_k\mathcal F_m^\alpha\,d\alpha$. In any case, for~$D\ne\varnothing$
and~$m\ge2$, \eqref{eq:degree} and~\eqref{eq:tan} give
\begin{equation}\label{eq:allnumerical}
 j_m=L_f+\binom m2(j_2-L_f)< L_f+2m(m-1)(g-1).
\end{equation}
In this identity~$j_2$ counts the entire filtration, including any slopes above~$yd$.

\section{Self-intersection of a marked section}\label{sec:mark}

The branch points of a ramified double cover give marked points on the quotient. The estimate below
controls their contribution to the Hodge degree. For rational configurations
see~\cite[Proposition~2.3]{Xing}, and for one section in genus at least two under a condition on
rational components see~\cite[Proposition~5.1]{XingHeight}. We prove the form needed here in all genera
by comparing tangent frames along the boundary circles of a decomposition of the base.

\begin{lemma}\label{lem:mark}
Let~$p:Y\to C$ be a flat projective family of connected reduced nodal curves of arithmetic
genus~$h\ge0$, with~$Y$ a smooth complex surface and~$C$ a smooth connected projective complex curve.
Fix a finite set~$A\subset C$ containing the singular values and suppose that~$d_C=2g(C)-2+|A|>0$.
Let~$S_1,\ldots,S_n$ be disjoint sections through the smooth locus of~$p$, with~$n\ge1$ and~$2h-2+n>0$.
We use~$S_i$ for both the section and its image, and call its point on a fibre a mark.

Assume that whenever a connected subcurve of a fibre has arithmetic genus zero and meets the rest of
that fibre at a single node, it carries at least two marks. Then for~$1\le i\le n$,
\begin{equation}\label{eq:mark}
 |S_i^2|\le d_C\,.
\end{equation}
\end{lemma}

\begin{proof}
Fix~$i$ and identify the section with~$C$. Along the section the differential of~$p$ splits via the
section itself. Thus its normal line is~$N=S_i^*T_{Y/C}$, the vertical tangent line. In
particular~$N\simeq\OO_Y(S_i)|_{S_i}$ and the marked cotangent degree is~$\deg S_i^*\omega_{Y/C}=-\deg
N=-S_i^2$. We compute this degree by comparing frames of~$N$ along circles in the smooth part of the
base.

\emph{Monodromy with a frame.} In a smooth oriented fibre replace mark~$i$ by the circle~$\partial$ of
oriented tangent rays and remove the other marks. Write~$\Sigma$ for the resulting surface
and~$\Mod(\Sigma)$ for the group of orientation-preserving diffeomorphisms up to isotopy,
fixing~$\partial$ pointwise. Multiplication is composition, with the rightmost map acting first.
Punctures may be permuted, though the monodromies here preserve their labels. Fix a base
point~$o\in\partial$. Write~$T$ for the positive (right-handed) Dehn twist about a curve parallel
to~$\partial$. It is central and nontrivial. Indeed a full twist at the boundary conjugates based loops
by the boundary loop up to inversion of the conjugating element. The fundamental group is free of
rank~$2h+n-1\ge2$, and the boundary word is nontrivial.

Use the fractional Dehn twist coefficient~$c:\Mod(\Sigma)\to\mathbb R$ of~\cite[Corollary~5,
Proposition~12 and Corollary~14]{FHT}. For~$a,b\in\Mod(\Sigma)$ and integers~$k$ it satisfies
\begin{equation}\label{eq:twist}
 c(T)=1,\qquad c(a^k)=k c(a),\qquad |c(ab)-c(a)-c(b)|\le1\,.
\end{equation}
It vanishes if~$a$ fixes the class of an arc from~$\partial$ to itself which cannot be homotoped
into~$\partial$ relative to its endpoints. Here arcs may also be simple loops based at~$o$, with
homotopies fixing both ends. Indeed, the strict right-veering criterion there rules out positive
coefficient for both~$a$ and~$a^{-1}$. The coefficient is invariant under conjugation and additive on
commuting pairs. For the first assertion apply the defect bound twice to~$ba^k b^{-1}$ and divide
by~$k\to\infty$. For the second use~$(ab)^k=a^kb^k$.

On a piece of~$C\setminus A$ carrying a nonvanishing frame~$u$ of~$N$, first trivialize the compact
smooth family locally, preserving the labelled sections. Near the distinguished section use smooth
fibre coordinates whose vertical derivative identifies~$u$ with~$1$ complex-linearly. After replacing
that mark by tangent rays and deleting the others, the boundary is parametrized by sending~$e^{\mathrm
i\varphi}$ to the ray of~$e^{\mathrm i\varphi}u$. The transition maps fix this boundary pointwise, so
their isotopy classes give a monodromy representation of the fundamental group, up to conjugation. In a
product~$\gamma_2\gamma_1$ we traverse~$\gamma_1$ first.

For an oriented loop~$\gamma$ with frame~$u$ along it, denote the coefficient of the resulting
monodromy by~$c_u(\gamma)$. Reversing the loop negates the coefficient. If~$v$ is another frame, then
\begin{equation}\label{eq:wind}
 c_v(\gamma)-c_u(\gamma)=\epsilon\,\operatorname{wind}_\gamma(v/u)\,,
\end{equation}
where winding is the degree of the normalized ratio to the unit circle and~$\epsilon\in\{1,-1\}$
depends only on the convention for transport. To see the factor in~\eqref{eq:wind}, deform the frame
change to~$e^{2\pi\mathrm i kt}$ for~$0\le t\le1$. In an annular neighbourhood of~$\partial$, extend
the angular change by multiplying~$2\pi kt$ by a function equal to one on~$\partial$ and zero on the
other edge. The return map changes by~$T^{\epsilon k}$. Now use centrality and~\eqref{eq:twist}.

\emph{Loops about singular values.} On a small disk about a point of~$A$ use a frame extending over the
disk. Its boundary coefficient is zero. Remove disjoint small plumbing regions at the nodes. The
remaining smooth family with boundary is trivial over the disk, respecting the marked disks and the
specified frame up to homotopy. One can extend the local horizontal lifts on these disks and near the
node boundaries by a partition of unity and transport along radial segments. At each node there are
coordinates~$xy=t$ with~$t$ the base parameter. On the annulus~$y=t/x$ one turn of~$t$ rotates one end
by a full turn relative to the other. Thus the return map is a product of twists about disjoint
vanishing circles, with no extra rotation at the mark.

For each vanishing circle we choose a based simple loop that avoids its twist annulus and is essential
relative to~$\partial$. For a nonseparating circle, cut along it and run the loop around one of the two
new boundary components. After gluing and capping~$\partial$ this represents the nonseparating circle
up to conjugacy.

For a separating circle, the side containing~$\partial$ must have a handle or another puncture. Indeed,
cutting along all the circles and capping the resulting ends gives the normalization of the singular
fibre. The components on the chosen side form a connected subcurve attached at a single node. Its
arithmetic genus is the sum of its normalization genera and the cycle rank of its internal dual graph,
hence is the genus of the side after capping and filling punctures. A side of genus zero with no other
mark would violate the hypothesis. We may thus run a loop through a handle or around another puncture.
A handle loop remains nontrivial after filling and capping. A loop around another puncture cannot be a
power of the boundary loop. In a standard free basis the boundary word is a product of~$h$ commutators
and the~$n-1$ peripheral generators, cyclically reduced of length~$4h+n-1>1$. A conjugate of a
peripheral generator has cyclically reduced length one. Each twist therefore fixes an essential arc
class and has coefficient zero. The twists commute, so their product also has coefficient zero.

\emph{Summing over the base.} Remove the interiors of the chosen disks. Cut the remaining oriented
surface into pairs of pants, that is, spheres with three open disks removed. There are~$d_C$ pieces by
Euler characteristic, also when~$A$ is empty. Trivialize~$N$ separately on each pair of pants~$P$ by a
frame~$u_P$. With the induced boundary orientations, the three boundary monodromies based by suitable
paths have product one in a suitable order, since the framing extends over~$P$. By~\eqref{eq:twist} and
inversion,
\begin{equation}\label{eq:pants}
 \left|\sum_{\gamma\subset\partial P}c_{u_P}(\gamma)\right|\le1\,.
\end{equation}
Here and below the boundary sum is over circles before gluing.

Include the disks with their extending frames. For each glued circle orient it as the boundary of one
side, say~$P$, and let~$Q$ be the opposite side. The two contributions sum
to~$c_{u_P}(\gamma)-c_{u_Q}(\gamma)$, also for two sides of the same piece. By~\eqref{eq:wind} this is
the winding of~$u_P/u_Q$ up to the same sign on every circle. To see how these terms measure the
degree, choose a common frame~$v$ along each cut. Extend these common frames to sections on the pieces
with isolated zeros in the interiors. In the trivialization of that piece the sum of the signed indices
is the boundary winding. The two sides of a cut contribute
\begin{equation*}
 \operatorname{wind}_\gamma(v/u_P)+\operatorname{wind}_{-\gamma}(v/u_Q)
 =-\operatorname{wind}_\gamma(u_P/u_Q)\,.
\end{equation*}
All the indices together count~$\deg N$. Thus the sum of the boundary coefficients over all pieces
is~$-\epsilon\deg N$. The disk contributions vanish, so
\begin{equation*}
 |S_i^2|=\left|\sum_P\sum_{\gamma\subset\partial P}c_{u_P}(\gamma)\right|\le d_C
\end{equation*}
by~\eqref{eq:pants}, with~$P$ running over pairs of pants.
\end{proof}

\begin{example}\label{ex:tail}
Consider the configuration from~\cite[Example~2.2]{Xing}. On~$\PP^1_x\times\PP^1_t$ over the second
factor take the sections~$x=0,1,\infty,t$ and blow up the three collisions. For~$A=\{0,1,\infty\}$ we
have~$d_C=1$. Each component in a singular fibre carries two marks. The diagonal has square~$2-3=-1$
after the blowups, and the three constant sections each have square~$0-1=-1$. Blowing up once more
where a section meets a smooth point of the fibre over~$0$ lowers its square to~$-2$ without
changing~$A$. The new rational component carries just that mark.
\end{example}

\section{The contribution of a double cover}\label{sec:cover}

The Hodge degree of a double cover can be computed on a smooth quotient if one first blows up the
isolated fixed points. Their contribution has a favourable sign. The horizontal branch curves supply
the marked sections of Lemma~\ref{lem:mark}.

\begin{proposition}\label{prop:cover}
Under the assumptions of Theorem~\ref{thm:speed}, suppose the generic fibre admits an involution
over~$\C(B)$ whose smooth quotient has genus~$h$. If~$n=2g+2-4h>0$, then
\begin{equation}\label{eq:cover}
 L_f\le \frac{g+1}{2}+h\,.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Ordering the ramification points.} The involution extends to an automorphism~$\iota$ of~$X$
over~$B$. At each closed point of~$B$ the surface gives the minimal regular model over the local
discrete valuation ring. The generic curve has positive genus and~$H^0(X_\eta,\OO_{X_\eta})=K_0$ by
properness and geometric connectedness. Uniqueness applied with the generic identification changed by
the involution gives the extension~\cite[Definition~55.8.4 and Lemma~55.10.1]{Stacks}. These local
isomorphisms spread to neighbourhoods and agree on overlaps by separatedness.

At a fixed point where~$f$ is smooth the derivative on the vertical tangent line is~$-1$. Otherwise the
derivative is a finite-order matrix with both eigenvalues one, hence the identity. A finite-order
action is locally linear in analytic coordinates, as one sees by averaging a coordinate map against the
inverse linear action. Local identity would contradict nontriviality. The fixed locus is thus smooth,
with no vertical curve, and it is finite \'etale over~$U=B\setminus D$. Its degree there is~$n$ by
Riemann--Hurwitz.

Take a connected component of the cover of~$U$ ordering these~$n$ points. Compactifying gives a finite
map~$\rho:B'\to B$ of degree~$\ell_0$, unramified off~$D$. Use the resolved base change~$f':X'\to B'$
of Section~\ref{sec:rank}, with~$b'=g(B')$,~$d'=\ell_0d$ and~$\lambda'=\ell_0\lambda$. The involution
again extends by minimality. We use~$\iota$ for its extension to~$X'$.

\emph{The quotient model.} The ordered fixed points extend to sections by properness. They exhaust the
horizontal fixed curves by closure from the smooth locus over~$B'\setminus D'$, and they are disjoint
by smoothness of the fixed locus. No section passes through a node~$xy=t$, since two functions
vanishing at zero cannot have product~$t$. The remaining fixed points are isolated nodes. Local
linearization forces both eigenvalues there to be~$-1$, since a~$+1$ direction would give a fixed
curve. Thus the branches are preserved, and we can take
\begin{equation*}
 xy=t,\qquad \iota(x,y)=(-x,-y)
\end{equation*}
by replacing~$x$ by~$(x-\iota^*x)/2$, a unit times~$x$, and adjusting~$y$ to preserve the product.

Let~$N_0$ count these fixed nodes. Blow them up by~$\alpha:Z\to X'$, with exceptional curves~$F_j$
for~$1\le j\le N_0$. Let~$\pi:Z\to Y$ be the quotient by the lifted involution and~$p:Y\to B'$ the
induced family. In the chart~$(x,u=y/x)$ one has~$t=x^2u$. The involution negates~$x$ and fixes~$u$, so
in quotient coordinates~$(w=x^2,u)$ we have~$t=wu$. The other chart interchanges~$x,y$. Along a
horizontal fixed curve the quotient squares a transverse coordinate. Elsewhere the action is free. The
surface~$Y$ is smooth and projective, projectivity following from the finite group quotient. The fibres
of~$p$ are reduced and nodal, smooth off~$D'$, and connected as images of connected fibres. The
morphism is flat by torsion-freeness over the local discrete valuation rings of~$B'$. Its fibres have
arithmetic genus~$h$.

Write~$S_i$ for the images of the ordered sections,~$J_j$ for~$\pi(F_j)$ and put
\begin{equation*}
 S=\sum_{i=1}^n S_i,\qquad R=S+\sum_{j=1}^{N_0}J_j\,.
\end{equation*}
The branch divisor~$R$ is a disjoint union of smooth curves. Each~$J_j$ is rational with square~$-2$,
since~$\pi^*J_j=2F_j$ and~$F_j^2=-1$.

\emph{The condition on rational subcurves.} For a surface over~$B'$ we use the same relative canonical
divisor convention as for~$X'$. The ramification and blowup formulas give
\begin{equation*}
 \pi^*(K_{Y/B'}+R/2)=K_{Z/B'}
 =\alpha^*K_{X'/B'}+\sum_{j=1}^{N_0}F_j\,.
\end{equation*}
Cancelling the exceptional curves shows that~$K_{Y/B'}+S/2$ has nonnegative intersection with every
fibre component, since its pullback is~$\alpha^*K_{X'/B'}$. If a connected subcurve~$H$ of arithmetic
genus zero meets the rest of a fibre at one node, then~$H^2=-1$ by intersection with the whole fibre.
Adjunction gives~$K_{Y/B'}\cdot H=-1$, so~$S\cdot H\ge2$. Each section meets its fibre transversely at
a smooth point, so this intersection counts distinct marks on~$H$. Since~$2h-2+n=2(g-h)>0$,
Lemma~\ref{lem:mark} applies with~$A=D'$. In particular,
\begin{equation}\label{eq:P}
 P:=\sum_{i=1}^n(-S_i^2)\le nd'\,.
\end{equation}

\emph{The degree calculation.} Put~$\lambda_Y=\deg p_*\omega_{Y/B'}$, with degree zero for the zero
bundle. The quotient map is finite flat of degree two by the local equations. A local anti-invariant
generator squares to a branch equation, so for a line bundle~$M$ on~$Y$ we have
\begin{equation*}
 \pi_*\OO_Z=\OO_Y\oplus M^{-1},\qquad M^{\otimes2}\simeq\OO_Y(R)\,.
\end{equation*}
Applying~$R^1p_*$ exhibits~$R^1p_*\OO_Y$ as a direct summand of~$R^1f'_*\OO_{X'}$, since~$\pi$ is
finite and~$\alpha_*\OO_Z=\OO_{X'}$,~$R^1\alpha_*\OO_Z=0$. Relative duality gives the same assertion
for the Hodge bundles. The subbundle inequality~\eqref{eq:inputs} on~$X'$ yields~$\lambda_Y\le hd'/2$,
including the case~$h=0$. This uses no minimality assumption on~$Y$.

Write~$K_Y$ for the canonical divisor of~$Y$. Surface Riemann--Roch for~$M^{-1}$ gives
\begin{align*}
 \chi(\OO_{X'})=\chi(\OO_Z)
 &=2\chi(\OO_Y)+\frac{R^2+2K_Y\cdot R}{8}\\
 &=2\chi(\OO_Y)+\frac{4n(b'-1)+P-2N_0}{8}\,.
\end{align*}
Indeed adjunction gives~$S_i^2+2K_Y\cdot S_i=4(b'-1)-S_i^2$, while each~$J_j$ contributes~$-2$.
Applying~\eqref{eq:chi} to~$X'$ and~$Y$ gives~$\chi(\OO_{X'})=(g-1)(b'-1)+\lambda'$
and~$\chi(\OO_Y)=(h-1)(b'-1)+\lambda_Y$. Its proof uses only connected reduced nodal fibres and
relative duality, so it also applies when~$h=0$ or~$1$. As~$g-1=2(h-1)+n/2$, the base terms cancel and
we obtain
\begin{equation}\label{eq:hodgecover}
 \lambda'=2\lambda_Y+\frac{P}{8}-\frac{N_0}{4}\,.
\end{equation}
Substituting~\eqref{eq:P} and~$\lambda_Y\le hd'/2$ into~\eqref{eq:hodgecover} and using~$N_0\ge0$, we
obtain~$L_f=2\lambda'/d'\le2h+n/4=(g+1)/2+h$.
\end{proof}

\section{Bounds from the complete canonical system}\label{sec:complete}

The complete canonical system detects the hyperelliptic involution. For a nonhyperelliptic curve we can
use the kernel of quadratic multiplication, which is particularly effective in small genus. We use
these two facts to recover the inequalities in~\cite[Theorems~A and B]{Xing}.

\begin{lemma}\label{lem:canonical}
For the geometric generic fibre~$F$, either the complete canonical map is birational
and~$q(H^0(F,\omega_F))=3g-3$, or it has degree two onto a curve of genus zero. The second case occurs
exactly when~$F$ is hyperelliptic.
\end{lemma}

\begin{proof}
The canonical system has no base point. Indeed~$h^0(\OO_F(x))=1$ for every point~$x$ since~$F$ has no
degree-one map to a line, so Riemann--Roch gives~$h^0(\omega_F(-x))=g-1$. If distinct points~$x,y$ have
the same image, then~$h^0(\omega_F(-x-y))=g-1$, hence~$h^0(\OO_F(x+y))=2$. This pencil has no fixed
point by the degree-one argument, so it defines a double cover of a projective line. Thus on a
nonhyperelliptic curve the map is birational, and the birational calculation in Lemma~\ref{lem:rank}
with~$r=g$ gives the full rank~$3g-3$.

Conversely, let~$u:F\to\PP^1$ have degree two. The bundle~$u^*\OO_{\PP^1}(g-1)$ has degree~$2g-2$ and
at least~$g$ sections by pullback. Riemann--Roch and duality give a nonzero section of its inverse
tensored with~$\omega_F$. This tensor product has degree zero, so it is trivial. The~$g$ pulled-back
sections therefore give the entire canonical system. The canonical map is~$u$ followed by the embedding
by forms of degree~$g-1$.
\end{proof}

Recall that~$s_f$ counts all separating nodes on the regular model, including those on chains of
rational curves.

\begin{proposition}\label{prop:old}
Under the hypotheses of Theorem~\ref{thm:speed}, the following bounds hold.
\begin{enumerate}
\item If~$F$ is hyperelliptic, then~$4\lambda+s_f\le(g+1)d$.
\item If~$F$ is nonhyperelliptic, then~$g-L_f>(g-2)/g$.
\end{enumerate}
In particular~$L_f<g-1/3$ in every genus~$g\ge2$.
\end{proposition}

\begin{proof}
\emph{The hyperelliptic case.} The canonical system is defined over~$\C(B)$. By
Lemma~\ref{lem:canonical} it gives a quadratic extension of the function field of the normalized image,
since degree is unchanged by scalar extension. The corresponding involution is defined over~$\C(B)$
even if the genus-zero image has no chosen rational point. We apply the construction of
Proposition~\ref{prop:cover} with~$h=0$.

Keep~$\lambda,d,s_f$ for the original family. After the ordering cover of degree~$\ell_0$, the Hodge
and logarithmic degrees are~$\ell_0\lambda$ and~$\ell_0 d$. The number of separating nodes on the
resolved base change is~$\ell_0 s_f$. Indeed the dual graph has a vertex for each irreducible component
and an edge for each node, joining its two branches. A separating node is an edge whose deletion
disconnects this graph. At a point of ramification index~$e$ the resolution of~$xy=z^e$ replaces an
edge by a path of~$e$ edges. Deletion of any one of them disconnects the graph exactly when deletion of
the original edge did. The indices over each base point sum to~$\ell_0$.

Every separating node on this model is fixed. Otherwise it and its translate give two distinct
separating edges. Deleting both leaves three connected pieces in a chain, with the two end pieces
exchanged. Let~$H$ denote the subcurve at one end. It is disjoint from its translate, so it avoids the
isolated fixed points and is unchanged by their blowup. The disjoint union of~$H$ and its translate has
quotient isomorphic to~$H$. This quotient embeds in a fibre of~$Y$. Indeed, over an affine quotient
chart the restriction of functions to this closed union is surjective, and averaging a lift of an
invariant function makes the lift invariant as well.

Every connected subcurve of a nodal genus-zero fibre has arithmetic genus zero. The normalization
sequence expresses the arithmetic genus as the sum of the genera of the component normalizations plus
the number of independent cycles in the dual graph. Here all components are rational and the graph is a
tree. Thus~$H$ has arithmetic genus zero. It meets the rest of the reduced fibre once, so~$H^2=-1$.
Adjunction gives relative canonical degree~$-1$ on~$H$, contradicting nonnegativity on the resolved
base change.

With~$P$ and~$N_0$ on the ordered model, we thus have~$N_0\ge \ell_0 s_f$ in~\eqref{eq:hodgecover}.
There are~$2g+2$ branch sections and~$\lambda_Y=0$. Hence~\eqref{eq:P} and~\eqref{eq:hodgecover} give
\begin{equation*}
 4\ell_0\lambda+\ell_0 s_f\le4\ell_0\lambda+N_0=P/2\le(g+1)\ell_0 d\,.
\end{equation*}

\emph{The nonhyperelliptic case.} Here~$g\ge3$, since in genus two the base point free canonical pencil
has degree two. If~$D=\varnothing$, then~$L_f\le(g-1)/3$ by~\cite[Proposition~1.1]{Bieri}, which
suffices. Suppose~$D\ne\varnothing$. By Lemmas~\ref{lem:degree} and~\ref{lem:canonical} we have an
exact sequence
\begin{equation*}
 0\longrightarrow \mathcal K\longrightarrow\Sym^2 E\xrightarrow{\ m_2\ }W
 \longrightarrow \mathcal Q\longrightarrow0
\end{equation*}
where~$m_2$ is multiplication,~$\mathcal Q$ is torsion and~$\mathcal K$ is a subbundle because the
image is torsion-free on a smooth curve and hence locally free. Put~$k_2=\rk \mathcal
K=g(g+1)/2-(3g-3)=(g-2)(g-3)/2$. Symmetrization embeds~$\Sym^2 E$ into~$E\otimes E$.
By~\eqref{eq:inputs} and~\cite[Theorem~1.7]{BC}, the maximum slope of the tensor square is~$2\mu_1\le
d$. Hence~$\deg \mathcal K\le k_2d$, also for~$\mathcal K=0$.

For clarity we keep track of all the terms in the calculation of~\cite[Proposition~9.1]{Xing}.
Put~$\tau=\operatorname{length} \mathcal Q$,~$\epsilon_2=k_2d-\deg \mathcal K$
and~$\delta=(2g-2)d-\kappa$. We have~$\tau,\epsilon_2\ge0$ and~$\delta\ge1$ by~\eqref{eq:tan} and
integrality. Also~$\det(\Sym^2 E)\simeq(\det E)^{\otimes(g+1)}$. For a diagonal transition matrix each
entry occurs with exponent~$g+1$ among the pairwise products with repetition. The determinant identity
follows for all matrices by conjugation and density of diagonalizable matrices. Taking degrees gives
\begin{equation*}
 \lambda+\kappa=(g+1)\lambda-k_2d+\epsilon_2+\tau,\qquad
 g\lambda=(k_2+2g-2)d-(\tau+\epsilon_2+\delta)\,.
\end{equation*}
Since~$2(k_2+2g-2)=g^2-g+2$, this proves
\begin{equation}\label{eq:full}
 g-L_f=\frac{g-2}{g}+\frac{2(\tau+\epsilon_2+\delta)}{gd}>\frac{g-2}{g}\,.
\end{equation}
Finally~$g-L_f\ge(g-1)/2\ge1/2$ in the hyperelliptic case. Otherwise~$(g-2)/g\ge1/3$.
\end{proof}

\section{Mixed products across the last birational step}\label{sec:mixed}

Assume in this section that~$F$ is nonhyperelliptic and~$D\ne\varnothing$. Then~$g\ge3$, and
Lemma~\ref{lem:canonical} gives the full rank required in Proposition~\ref{prop:rankroute}.
Recall~$V_t,r_t,Q_t,y$ from~\eqref{eq:levels}. Set
\begin{equation}\label{eq:x}
 x=\max\{t\in[0,y]:V_t\text{ is birational}\},\qquad z=y-x,\qquad a=\frac{2g+1}{3}\,.
\end{equation}
The set is nonempty since~$V_0$ is birational. A larger system containing a birational one is
birational, since its ratios still generate the whole function field. The spaces decrease with~$t$ and
take their values from the left at positive jumps. Thus the set is precisely~$[0,x]$, possibly
just~$\{0\}$.

Choose a nonzero differential~$\sigma$ in~$V_y$ defined over~$\C(B)$, possible since this step comes
from a subbundle. By dividing the elements of~$V_t$ by~$\sigma$ we identify all the systems with
subspaces of the function field~$M=k(F)$ containing~$1$. We keep the same symbols for these spaces. In
degree two put~$Z_t=\sigma^{-2}(W_{\ge td})_{\bar\eta}\subset M$, so~$\dim_k Z_t=Q_t$
and~$V_vV_t\subseteq Z_{(v+t)/2}$. The field of the image of the system is~$k(V_t)=k(u/v:u,v\in V_t,\
v\ne0)$. It is independent of the choice of~$\sigma$.

\begin{lemma}\label{lem:field}
Suppose~$z>0$. Put~$U=\bigcup_{x<t\le y}V_t$ and~$K=k(U)$. Then~$K\subsetneq M$. If~$[M:K]=2$, the
corresponding involution is defined over~$\C(B)$. If~$\dim_k(V_0\cap K)>a$, then~$[M:K]=2$ and the
quotient has genus~$h<(g-1)/3$.
\end{lemma}

\begin{proof}
The union is the largest of finitely many nested nonbirational systems. Hence~$K$ is proper. If~$U=k$,
then~$K=k$ and the intersection has dimension one. Otherwise the system~$\sigma U$ defines a map of
degree~$[M:K]$. It comes from a subbundle of~$E$, so its map after removal of the common zero divisor
and its normalized image are defined over~$\C(B)$. The image is geometrically integral and its
normalization stays normal after extension of scalars in characteristic zero. The degree is unchanged
by this extension. In degree two, the quadratic extension over~$\C(B)$ thus supplies the required
involution of the smooth generic curve.

Finally, put~$R=V_0\cap K$. Since~$U\subseteq R\subseteq K$, we have~$k(R)=K$. If~$\dim_k R>a$,
applying Lemma~\ref{lem:rank} to~$\sigma R$ gives degree two and quotient genus~$h\le g-\dim_k
R<(g-1)/3$.
\end{proof}

If~$z>0$ and~$[M:K]=2$ with quotient genus~$h<(g-1)/3$, then~$2g+2-4h>0$ and
Proposition~\ref{prop:cover} gives
\begin{equation}\label{eq:smallcover}
 L_f\le(g+1)/2+h<(5g+1)/6\,.
\end{equation}
Set this case aside. Write~$a_0=\lfloor a\rfloor$ and~$\delta=a-a_0$. By Lemma~\ref{lem:field},
whenever~$z>0$ in the remaining cases,
\begin{equation}\label{eq:intersection}
 r_t\le\dim_k U\le\dim_k(V_0\cap K)\le a_0\qquad(x<t\le y).
\end{equation}

Taking equal factors in~\eqref{eq:mixed} and using Lemma~\ref{lem:rank} gives
\begin{equation}\label{eq:squares}
 Q_t\ge q(V_t)\ge
 \begin{cases}
 3r_t-3 & (0\le t\le x),\\
 2r_t-1 & (x<t\le y).
 \end{cases}
\end{equation}
Both expressions on their respective intervals are at least~$5r_t-2g-3$, by~$r_t\le g$
and~$3r_t\le2g+1$, respectively. Thus squares alone give
\begin{equation*}
 10L_f-(4g+6)y\le I:=2\int_0^y Q_t\,dt<L_f+4g-4\,,
\end{equation*}
and hence~$9L_f<8g+2$ since~$y\le1$. We will use mixed products to obtain a stronger estimate that also
retains a term of order one in the speed bound.

\paragraph{Products modulo the subfield.}
Suppose~$z>0$. For~$0\le t\le x$ write
\begin{equation*}
 R_t=V_t\cap K,\qquad S_t=\operatorname{im}(V_t\longrightarrow M/K),\qquad
 \rho_t=\dim_k R_t,\qquad \nu_t=\dim_k S_t=r_t-\rho_t\,.
\end{equation*}
Here~$M/K$ denotes the quotient of vector spaces over~$K$. Since~$U\subseteq V_t$ and~$k(V_t)=M$, we
have~$\dim_k U\le\rho_t\le a_0$ and~$\nu_t>0$.

For nonzero finite-dimensional~$k$-subspaces~$P\subset K$ and~$S\subset M/K$, let~$PS$ denote
the~$k$-span of the vectors~$ws$ for~$w\in P$,~$s\in S$. We will use
\begin{equation}\label{eq:scalar}
 \dim_k PS\ge
 \begin{cases}
 \dim_k P+\dim_k S-1 &\text{always},\\
 2\dim_k P+\dim_k S-2 &\text{if }\dim_K\langle S\rangle_K\ge2,
 \end{cases}
\end{equation}
where~$\langle S\rangle_K$ denotes the~$K$-span. Choose a~$K$-linear functional~$\ell:M/K\to K$ nonzero
on~$S$ and put~$S'=S\cap\ker\ell$. The image of~$PS$ is~$P\ell(S)$ and the kernel contains~$PS'$. By
the order estimate in Lemma~\ref{lem:rank},
\begin{equation*}
 \dim_k PS\ge\dim_k P+\dim_k\ell(S)-1+\dim_k PS'.
\end{equation*}
Multiplication by any nonzero member of~$P$ gives~$\dim_k PS'\ge\dim_k S'$, proving the first bound by
rank-nullity. In the second case choose~$\ell$ vanishing on one of two~$K$-independent elements of~$S$
and nonzero on the other. Now~$S'\ne0$, so the first bound gives~$\dim_k PS'\ge\dim_k P+\dim_k S'-1$.
Substitution proves the second bound.

\begin{lemma}\label{lem:mixed}
Suppose~$z>0$ and~\eqref{eq:intersection} holds. For~$0<u<z$ put~$p=x+u/2$. If~$x<v\le y$,~$0\le t\le
x$ and~$v+t=2p$, then
\begin{equation}\label{eq:bonus}
 Q_p\ge q(V_p)+\max\{r_{x+u},\,r_v+r_t-a_0-1\}.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:mixed}, the spaces~$V_p^2$,~$V_{x+u}V_x$ and~$V_vV_t$ all lie in the space~$Z_p$ of
dimension~$Q_p$. Under projection to~$M/K$ the first maps to zero, since~$V_p\subset K$. The second
maps onto~$V_{x+u}S_x$, of dimension at least~$r_{x+u}$ by~\eqref{eq:scalar}. The third maps onto~$V_v
S_t$, of dimension at least~$r_v+\nu_t-1\ge r_v+r_t-a_0-1$. The images may meet, so we add only the
larger lower bound to the kernel contribution~$q(V_p)$.
\end{proof}

\paragraph{Products to the left of the threshold.}
For~$z>0$ put~$m=\dim_k U$. We measure the loss of rank on the two sides of~$x$ by
\begin{equation}\label{eq:loss}
 A(w)=g-r_{x-w}\quad(0\le w\le x),\qquad
 \beta(u)=a-r_{x+u}\quad(0<u\le z),\qquad \epsilon=a_0-m\,.
\end{equation}
We set~$\beta(0)=a-m=\epsilon+\delta$ by the right limit, using~$U$ instead of~$V_x$ at this endpoint.
Thus~$\beta(u)\ge\epsilon+\delta$ and~$\epsilon$ is a nonnegative integer.

\begin{lemma}\label{lem:left}
Assume~$z>0$,~\eqref{eq:intersection} and~$[M:K]\ge3$, allowing~$K=k$ and infinite degree. For~$0<w<x$
put~$p=x-w/2$ and~$t=x-w$. Then
\begin{equation}\label{eq:left}
 Q_p\ge 2r_p+r_t-3-\epsilon
 =3r_p-3+A(w/2)-A(w)-\epsilon.
\end{equation}
\end{lemma}

\begin{proof}
If~$A(w/2)\le\epsilon$, then~$r_t-r_p\le\epsilon$ and~\eqref{eq:squares} suffices.
Otherwise~$A(w/2)\ge\epsilon+1$ by integrality.

Since~$x+t=2p$ and~$U\subseteq V_x\subseteq V_p\subseteq V_t$, \eqref{eq:mixed}
gives~$V_p^2+UV_t\subseteq Z_p$.

Suppose first that~$S_t$ spans a line over~$K$. Choose~$b_1\in V_t\setminus K$ whose class spans it.
Then~$V_t\subset K+Kb_1$, so~$K(b_1)=M$ by birationality. The elements~$1,b_1,b_1^2$ are independent
over~$K$. Count the products in the successive subspaces
\begin{equation*}
 K\subset K+Kb_1\subset K+Kb_1+Kb_1^2\,.
\end{equation*}
The first contains~$R_p^2$, of dimension at least~$2\rho_p-1$. Modulo the first,~$UV_t$ contributes at
least~$m+\nu_t-1$ by~\eqref{eq:scalar}. Modulo the second, the coefficients of~$b_1^2$ from~$V_p^2$
span the square of the space of~$b_1$-coefficients of~$V_p$. The coefficient map on~$V_p$ has
kernel~$R_p$, so its image has dimension~$\nu_p$ and its square contributes at least~$2\nu_p-1$. Adding
gives
\begin{equation*}
 Q_p\ge2r_p+m+\nu_t-3
 \ge 2r_p+r_t-3-\epsilon
\end{equation*}
since~$\rho_t\le a_0$. This implies~\eqref{eq:left}.

If~$S_t$ spans at least two dimensions over~$K$, use~$UV_t$ alone. Its intersection with~$K$
contains~$UR_t$ and its projection to~$M/K$ is~$US_t$. The order bound and the second line
of~\eqref{eq:scalar} give
\begin{equation*}
 Q_p\ge(m+\rho_t-1)+(2m+\nu_t-2)=3m+r_t-3.
\end{equation*}
Subtracting the right side of~\eqref{eq:left} gives
\begin{equation*}
 3m-2r_p+\epsilon=3a_0-2g+2A(w/2)-2\epsilon\ge-1+2=1,
\end{equation*}
since~$3a_0\ge2g-1$.\qedhere

\end{proof}

\paragraph{Degree two.}
For the rest of this section assume~$g\ge7$ and put
\begin{equation*}
 \gamma=\frac6{g-1},\qquad \alpha=2-\gamma.
\end{equation*}
Thus~$0<\gamma\le1$. The identity~$\gamma(g-a)=2$ will convert the loss in canonical rank into the
correction to the speed bound. In degree two the three powers used in Lemma~\ref{lem:left} can be
dependent. We use the genus of the quotient instead.

\begin{lemma}\label{lem:tworank}
Suppose~$z>0$,~$[M:K]=2$ and the smooth curve with function field~$K$ has genus~$h\ge(g-1)/3$. For
every~$x<v\le y$,
\begin{equation}\label{eq:tworank}
 2q(V_v)+r_v\ge7r_v-g-6+\gamma(g-r_v).
\end{equation}
\end{lemma}

\begin{proof}
Write~$r=r_v$. For~$r\le(g+1)/2$ the bound~$q(V_v)\ge2r-1$ suffices. Indeed~$g+4-2r-\gamma(g-r)$ is
decreasing in~$r$ and vanishes at~$(g+1)/2$. Suppose~$r>(g+1)/2$. If~$k(V_v)\subsetneq K$, the map
would have degree at least four, forcing~$4(r-1)\le2g-2$ by~Lemma~\ref{lem:rank}. Hence~$k(V_v)=K$ and
the induced system on the quotient is birational. Applying~Lemma~\ref{lem:rank} to~$\sigma V_v$ gives
\begin{equation*}
 q(V_v)\ge2r-1+\min\{r-2,h\}\,.
\end{equation*}
Thus~$2q(V_v)+r-(7r-g-6)\ge\min\{g,g+4+2h-2r\}$. Since~$r\le a$ by~\eqref{eq:intersection}
and~$h\ge(g-1)/3$, the latter minimum is at least~$\min\{g,(g+8)/3\}\ge3$. Here~$\gamma(g-r)<3$.
\end{proof}

\begin{proposition}\label{prop:balance}
Assume~$g\ge7$,~$D\ne\varnothing$ and~$F$ nonhyperelliptic. Suppose~$z=0$, or~$z>0$
with~\eqref{eq:intersection} and~$x\ge z$. In the latter case, if~$[M:K]=2$, assume also that the
quotient has genus~$h\ge(g-1)/3$. Then
\begin{equation}\label{eq:balance}
 I\ge7L_f-(g+6)y+\min\{y,\gamma(gy-L_f)\}.
\end{equation}

\end{proposition}

We prove the proposition in two steps. First we express the gain from products across the threshold in
terms of two decreasing integer-valued functions. Then we estimate their contribution by integrating
over their level sets.

\paragraph{Reduction to rank losses.}
On~$[0,x]$ the square estimate gives
\begin{equation*}
 2Q_t\ge 6r_t-6=7r_t-g-6+(g-r_t).
\end{equation*}
Since~$\gamma\le1$ and~$\int_0^y(g-r_t)\,dt=gy-L_f$, this proves~\eqref{eq:balance} for~$z=0$. If~$z>0$
and~$[M:K]=2$, use~$v=x+u$,~$t=x$ in Lemma~\ref{lem:mixed}. It gives~$Q_{x+u/2}-q(V_{x+u/2})\ge
r_{x+u}$. Integrating over~$0<u<z$ and retaining the squares on the entire interval gives
\begin{equation*}
 2\int_x^y Q_p\,dp\ge\int_x^y(2q(V_p)+r_p)\,dp
 \ge\int_x^y\bigl(7r_p-g-6+\gamma(g-r_p)\bigr)\,dp
\end{equation*}
by Lemma~\ref{lem:tworank}. This too implies~\eqref{eq:balance}.

Assume henceforth that~$[M:K]\ge3$ and~$x\ge z>0$. With~\eqref{eq:loss} put
\begin{equation}\label{eq:deficits}
 H=\int_0^x A(w)\,dw,\qquad T=\int_0^z\beta(u)\,du,\qquad L_f=gx+az-H-T.
\end{equation}
The last identity follows from~\eqref{eq:integrals}. Write~$t_+=\max(t,0)$ for the positive part of a
real number. The two functions we use are~$A$ on~$[0,x]$ and
\begin{equation*}
 B_1(s)=\beta(z-s)-\epsilon-\delta\quad(0\le s\le z),\qquad
 T_1=\int_0^z B_1(s)\,ds=T-(\epsilon+\delta)z.
\end{equation*}
Both functions are nonnegative, integer-valued and nonincreasing. Put~$k_*=g-1-a_0$ and define
\begin{align}
 G_\epsilon&=\int_0^x\bigl(A(w/2)-A(w)-\epsilon\bigr)_+\,dw,\label{eq:leftgain}\\
 \mathcal D(s)&=\min_{0\le w\le s}
 \bigl(\min\{A(w),k_*\}+B_1(s-w)\bigr)\quad(0\le s<z).\label{eq:rightcost}
\end{align}
The minimum exists since the values are finite in number. The function~$\mathcal D$ is nonincreasing,
since increasing~$s$ allows all previous choices of~$w$ while the second summand cannot increase.

We claim that
\begin{align}
 \mathcal R&:=I-7L_f+(g+6)y-2z\notag\\
 &\ge H+G_\epsilon+(2\epsilon+3\delta)z+3T_1-\int_0^z\mathcal D(s)\,ds.
 \label{eq:remainder}
\end{align}
Indeed, twice the integral of the two bounds in~\eqref{eq:squares} is
\begin{equation*}
 I_0=(6g-6)x+(4a-2)z-6H-4T.
\end{equation*}
On the left of~$x$, the larger of the square bound and~\eqref{eq:left} adds~$G_\epsilon$ to~$I_0$,
since~$p=x-w/2$ and~$2\,dp=-dw$. On the right take
\begin{equation}\label{eq:pair}
 0<u<z,\quad s=z-u,\quad p=x+u/2,\quad v=x+u+w,\quad t=x-w,\quad 0\le w\le s.
\end{equation}
Since~$x\ge z$, we have~$0\le t\le x<v\le y$ and~$v+t=2p$. In~\eqref{eq:bonus} the two entries in the
maximum are
\begin{equation*}
 g-1-\epsilon-k_*-B_1(s),\qquad g-1-\epsilon-A(w)-B_1(s-w).
\end{equation*}
If~$A(w)>k_*$, use the first entry and~$B_1(s)\le B_1(s-w)$. Otherwise use the second. Optimizing
in~$w$ adds at least~$g-1-\epsilon-\mathcal D(s)$ to the square bound at~$p$. Integrating
with~$2\,dp=du$ gives
\begin{equation*}
 I\ge I_0+G_\epsilon+(g-1-\epsilon)z-\int_0^z\mathcal D(s)\,ds.
\end{equation*}
Substitution of~\eqref{eq:deficits} and~$3a=2g+1$ proves~\eqref{eq:remainder}.

\paragraph{Lengths of the level sets.}
For each integer~$i\ge1$ set
\begin{equation*}
 h_i=|\{w\in[0,x]: A(w)\ge i\}|,\qquad
 e_i=|\{s\in[0,z]: B_1(s)\ge i\}|,
\end{equation*}
where the bars denote length. These are initial intervals up to endpoints. Hence~$H=\sum_i h_i$
and~$T_1=\sum_i e_i$, with only finitely many nonzero terms. Counting the integers~$i$ with~$A(w)<i\le
A(w/2)-\epsilon$ also gives
\begin{equation}\label{eq:leftlayers}
 G_\epsilon=\sum_{i\ge1}\bigl(\min(2h_{i+\epsilon},x)-h_i\bigr)_+.
\end{equation}

\begin{lemma}\label{lem:cost}
For~$g\ge17$ set~$E_*=0$. For~$7\le g\le16$ one has~$1\le k_*\le4$, and we set
\begin{equation*}
 d_1=1,\quad d_2=4/3,\quad d_3=d_4=3/2,\qquad
 E_*=(k_*+2)(d_{k_*}-\alpha)_+ .
\end{equation*}
In both ranges,
\begin{equation}\label{eq:cost}
 \int_0^z\mathcal D(s)\,ds
 \le\sum_{i=1}^{k_*}\min(z,\alpha h_i)+(1+\alpha)T_1+E_* z .
\end{equation}
\end{lemma}

\begin{proof}
For~$g\ge17$ we have~$\alpha\ge13/8$ and~$\alpha(\alpha-1)\ge1$. Choose~$w=s/\alpha$
in~\eqref{eq:rightcost}. The integral of~$\min(A(s/\alpha),k_*)$ is the sum in~\eqref{eq:cost}. The
other integral is at most~$\alpha T_1/(\alpha-1)\le(1+\alpha)T_1$.

For~$7\le g\le16$ we choose the two arguments in~\eqref{eq:rightcost} separately for each integer
level. First remove the~$j$ initial levels of~$\min(A,k_*)$ for which~$\alpha h_i>z$.
Replacing~$\min(A,k_*)$ by~$P=(\min(A,k_*)-j)_+$ decreases the minimum by at most~$j$, costing at
most~$jz$ in the integral. This is precisely the sum of the first~$j$ terms in~\eqref{eq:cost}.
Put~$p_i=|\{w\in[0,z]:P(w)\ge i\}|$, so that~$p_i=h_{j+i}$ for~$1\le i\le k_*-j$ and~$p_i=0$ thereafter.

Let~$D_l$ be the length of the set on which the modified minimum is at least~$l$. For positive
integers~$i,j'$ with~$i+j'=l+1$ we have
\begin{equation*}
 D_l\le p_i+e_{j'}.
\end{equation*}
Indeed, when~$s>p_i+e_{j'}$ choose~$w>p_i$ with~$s-w>e_{j'}$. The summands are at most~$i-1$
and~$j'-1$, respectively. Summing these bounds for~$l=1,2,\ldots$ estimates the integral of the
modified minimum. For each~$l$ we choose~$i$ as indicated below, with~$j'=l+1-i$. Repeat the final
index of each row indefinitely.
\begin{equation*}
\begin{array}{c|l|l}
 k_* & i\text{ in order of increasing }l & \text{upper bound for }\sum_l D_l\\ \hline
 1 &1,2,2,\ldots &p_1+2e_1+\sum_{j'\ge2}e_{j'}\\
 2 &1,2,2,3,3,\ldots &p_1+2p_2+2e_1+2e_2+\sum_{j'\ge3}e_{j'}\\
 2 &1,2,3,3,\ldots &p_1+p_2+3e_1+\sum_{j'\ge2}e_{j'}\\
 3,4 &1,2,2,3,4,4,5,5,\ldots
 &p_1+2p_2+p_3+2p_4+2e_1+3e_2+2e_3+\sum_{j'\ge4}e_{j'}
\end{array}
\end{equation*}
For~$k_*=2$ average the two rows with weights~$2/3,1/3$. The terms involving~$p_i$
become~$p_1+5p_2/3\le4(p_1+p_2)/3$. The coefficients of~$e_1,e_2$ become~$7/3,5/3$. In the last row
use~$p_1\ge p_2$,~$p_3\ge p_4$ and~$e_1\ge e_2$. In each case the sum is bounded by
\begin{equation*}
 d_{k_*}\sum_i p_i+(1+d_{k_*})(e_1+e_2)+2\sum_{i\ge3} e_i .
\end{equation*} Replacing~$d_{k_*}$ by~$\alpha$ in these estimates requires at most~$E_*z$ extra since
each length is at most~$z$ and there are at most~$k_*$ nonzero~$p_i$. Since~$1+\alpha\ge2$, adding
back~$jz$ proves~\eqref{eq:cost}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:balance}]
It remains to treat~$[M:K]\ge3$ and~$x\ge z>0$. Since~$\gamma(g-a)=2$ and~$y=x+z$, the desired bound is
equivalent to
\begin{equation}\label{eq:desired}
 \mathcal R\ge\min\{x-z,\gamma(H+T)\}.
\end{equation}
Put~$C_*=(3-\gamma)\delta-E_*$. By~\eqref{eq:remainder} and Lemma~\ref{lem:cost},
\begin{equation}\label{eq:totalcost}
 \mathcal R\ge H+G_\epsilon-\sum_{i=1}^{k_*}\min(z,\alpha h_i)
   +\gamma T+(\alpha\epsilon+C_*)z .
\end{equation}

\emph{The continuous estimate for~$g\ge17$.}
Here~$C_*\ge0$. Set~$\ell=\min(x,\alpha z)$ and~$\mathcal A(t)=\int_0^t A(w)\,dw$ on~$[0,x]$.
Integrating the signed correction up to~$\ell$ in~\eqref{eq:leftgain} gives
\begin{equation*}
 G_\epsilon\ge2\mathcal A(\ell/2)-\mathcal A(\ell)-\ell\epsilon .
\end{equation*}
The last term is covered by~$\alpha\epsilon z$ in~\eqref{eq:totalcost}. Since~$\mathcal
A(t)=\sum_i\min(t,h_i)$, each level of length~$h$ contributes at least
\begin{equation*}
 h+2\min(h,\ell/2)-\min(h,\ell)-\min(z,\alpha h).
\end{equation*}
For~$h\le\ell/2$ this is at least~$(2-\alpha)h=\gamma h$. Otherwise it is at least~$\max(h,\ell)-z$.
If~$\ell=\alpha z$, then~$(1-\gamma)\ell=\alpha(\alpha-1)z\ge z$, so this too is at least~$\gamma h$.
If~$\ell=x$, a single such level gives~$x-z$, and all other levels contribute nonnegatively. This
proves~\eqref{eq:desired}.

\emph{The integer estimates for~$7\le g\le16$.}
For use below put
\begin{equation*}
 M_*=
 \begin{cases}
 1/\alpha & k_*=1,\\
 1+(k_*-2)\gamma/\alpha+(2\gamma-1)_+/\alpha & k_*\ge2.
 \end{cases}
\end{equation*}
The following substitutions show that~$C_*\ge0$,~$k_*\le2\alpha^2$ and~$M_*\le\alpha+C_*$.
\begin{equation*}
\begin{array}{c|cccccccccc}
 g&7&8&9&10&11&12&13&14&15&16\\ \hline
 k_*&1&2&2&2&3&3&3&4&4&4\\
 \delta&0&2/3&1/3&0&2/3&1/3&0&2/3&1/3&0\\
 \alpha&1&8/7&5/4&4/3&7/5&16/11&3/2&20/13&11/7&8/5\\
 C_*&0&2/3&5/12&0&11/10&13/22&0&22/13&6/7&0\\
 M_*&1&13/8&7/5&5/4&11/7&23/16&4/3&8/5&17/11&3/2
\end{array}
\end{equation*}
If~$\epsilon=0$, formula~\eqref{eq:leftlayers} shows that each level contributes at
least~$\min(2h_i,x)-\min(z,\alpha h_i)$ to~$\mathcal R-\gamma T$. This is at least~$\gamma h_i$
for~$h_i\le x/2$ and at least~$x-z$ otherwise. As before this proves~\eqref{eq:desired}.

For~$\epsilon>0$ write~$\xi=1-\gamma=\alpha-1$ and~$\varphi(h)=\min(z,\alpha h)-\xi h$.
By~\eqref{eq:totalcost} it suffices to show
\begin{equation}\label{eq:lossbound}
 \sum_{i=1}^{k_*}\varphi(h_i)-G_\epsilon\le(\alpha\epsilon+C_*)z,
\end{equation}
unless we already have~$\mathcal R\ge x-z$. Since~$\varphi(h)\le z/\alpha$ for~$h\ge0$
and~$k_*\le2\alpha^2$, this holds for~$\epsilon\ge2$.

Suppose~$\epsilon=1$. If~$x\le2z/\alpha$, use~$h-\min(z,\alpha h)\ge-(1-1/\alpha)z$
in~\eqref{eq:totalcost}. Since~$T\ge z$, we get
\begin{equation*}
 \mathcal R\ge\bigl(2-k_*(1-1/\alpha)\bigr)z\ge(2/\alpha-1)z\ge x-z,
\end{equation*}
where the middle inequality follows from~$k_*\le4$ and~$1\le\alpha\le8/5$.

Finally let~$\epsilon=1$ and~$x\ge2z/\alpha$. For~$k_*=1$ use~$\varphi(h_1)\le M_*z$.
Otherwise~\eqref{eq:leftlayers} and~$0\le \xi\le1$ give
\begin{equation*}
 G_1\ge \xi\sum_{i=1}^{k_*-1}\bigl(2\min(h_{i+1},z/\alpha)-h_i\bigr).
\end{equation*}
Subtract this lower bound from~$\sum_{i=1}^{k_*}\varphi(h_i)$. The first term becomes~$\min(z,\alpha
h_1)\le z$. Each intermediate term is~$(\alpha-2\xi)\min(h_i,z/\alpha)\le\gamma z/\alpha$. The last
term is
\begin{equation*}
 \varphi(h_{k_*})-2\xi\min(h_{k_*},z/\alpha)\le(2\gamma-1)_+z/\alpha,
\end{equation*}
by considering the two sides of~$z/\alpha$. Their sum is at most~$M_*z\le(\alpha+C_*)z$,
proving~\eqref{eq:lossbound}. This completes the proof.
\end{proof}

\section{Proof of the uniform bound}\label{sec:end}

We first treat the low genera, where the space of quadratic relations is small. This argument will also
apply to the filtered systems in Section~\ref{sec:model}.

\begin{lemma}\label{lem:small}
Assume that~$F$ is nonhyperelliptic,~$D\ne\varnothing$ and~$3\le g\le6$. If~$z>0$,
assume~\eqref{eq:intersection}. Then~$6L_f<5g+1$.
\end{lemma}

\begin{proof}
Choose a basis of~$V_0$ adapted to the decreasing spaces~$V_t$. The weight~$w_i$ of the~$i$-th basis
vector is the largest~$t\in[0,y]$ for which it lies in~$V_t$. Thus~$\sum_i w_i=L_f$. For~$0\le s\le2y$
let~$\mathcal P_s\subset\Sym^2 V_0$ be spanned by the basis monomials with~$w_i+w_j\ge s$.
By~\eqref{eq:mixed} their images lie in~$Z_{s/2}$. Write~$N$ for the kernel of multiplication
on~$\Sym^2 V_0$. Then
\begin{equation*}
 I\ge\int_0^{2y}\bigl(\dim \mathcal P_s-\dim(N\cap \mathcal P_s)\bigr)\,ds.
\end{equation*}
The first dimension integrates to~$(g+1)L_f$, by summing the weights over~$i\le j$. We have~$\dim
N=k_2=(g-2)(g-3)/2$. For~$s=y+t$ both factors of every spanning monomial have weight at least~$t$, so
\begin{equation*}
 \dim(N\cap \mathcal P_{y+t})\le\dim(N\cap\Sym^2 V_t)=:k_t=r_t(r_t+1)/2-q(V_t).
\end{equation*}
Using~$k_2$ on the lower half and this estimate on the upper half gives
\begin{equation}\label{eq:kerint}
 I\ge(g+1)L_f-2k_2y+\int_0^y(k_2-k_t)\,dt .
\end{equation}

Put~$c=(g-3)(g-4)/(g-1)$. We claim~$k_2-k_t\ge c(g-r_t)$. For~$g=3,4$ this just says~$k_t\le k_2$.
For~$g=5,6$ we have~$c=1/2,6/5$, respectively. If~$V_t$ is birational of dimension~$r$, then~$r\ge3$
and~\eqref{eq:squares} gives~$k_t\le(r-2)(r-3)/2$. Thus~$k_2-k_t\ge(g-r)(g+r-5)/2$. Otherwise~$r\le
a_0$ and~$k_t\le(r-1)(r-2)/2$. In genus five the resulting lower bounds for~$r=1,2,3$ are~$3,3,2$, and
in genus six those for~$r=1,2,3,4$ are~$6,6,5,3$. These prove the claim.

Now~\eqref{eq:kerint} gives~$I\ge(g+1-c)L_f+(gc-2k_2)y$. As~$gc-2k_2\le0$ and~$y\le1$, the strict bound
in~\eqref{eq:integrals} yields
\begin{equation*}
 (g-c)L_f<4g-4+2k_2-gc=(g-c)\frac{5g+1}{6}.
\end{equation*}
Here~$g-c>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:speed}]
If~$f$ is smooth, Bieri~\cite[Proposition~1.1]{Bieri} gives~$L_f\le(g-1)/3$. For hyperelliptic~$F$ we
have~$L_f\le(g+1)/2$ by Proposition~\ref{prop:old}. Both bounds are strictly smaller than~$(5g+1)/6$
for~$g\ge2$.

Assume now that~$D\ne\varnothing$ and~$F$ is nonhyperelliptic. Use~$x,y,z,a$ from
Section~\ref{sec:mixed}. The case of a double cover with~$z>0$ and quotient genus~$h<(g-1)/3$ is
settled by~\eqref{eq:smallcover}. In every remaining case with~$z>0$ we have~\eqref{eq:intersection}.
Lemma~\ref{lem:small} applies when~$g\le6$. Suppose~$g\ge7$. If~$x<z$ then~$x<1/2$ and
\begin{equation}\label{eq:short}
 L_f\le gx+az\le a+(g-a)x<\frac{g+a}{2}=\frac{5g+1}{6}.
\end{equation}
For~$x\ge z$, including~$z=0$, combine Proposition~\ref{prop:balance} with~\eqref{eq:integrals}. If the
minimum in~\eqref{eq:balance} is~$y$, this gives~$6L_f<4g-4+(g+5)y\le5g+1$. Otherwise
\begin{align*}
 (6-\gamma)L_f
 &<4g-4+\bigl((1-\gamma)g+6\bigr)y\\
 &\le(5-\gamma)g+2=(6-\gamma)\frac{5g+1}{6},
\end{align*}
since~$\gamma(g-1)=6$. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:limit}]
Dividing~\eqref{eq:main} by~$g$ gives~$L_f/g<5/6+1/(6g)$. This implies the limit assertion and
gives~$L_f/g<8/9$ for~$g\ge3$. In genus two the canonical pencil gives a double cover of the line, so
Proposition~\ref{prop:old} gives~$L_f/g\le3/4$.
\end{proof}

\section{Filtered products on a cyclic triple cover}\label{sec:model}

We now isolate the numerical information used in the higher-degree case. Let~$C$ be a smooth
nonhyperelliptic complex projective curve of genus~$g\ge3$. Write~$V=H^0(C,\omega_C)$
and~$W_C=H^0(C,\omega_C^{\otimes2})$. Give a basis of~$V$ weights in~$[0,1]$ and let~$y$ be their
maximum. For~$0\le t\le y$ let~$V_t$ be the span of basis vectors of weight at least~$t$. The smallest
subspace of~$W_C$ required at level~$t$ by all product inclusions is
\begin{equation}\label{eq:model}
 P_t=\sum_{\substack{0\le v,w\le y\\v+w\ge2t}}V_vV_w\,.
\end{equation}
Thus~$P_t$ already counts the joint span, including all intersections between product spaces. Put
\begin{equation*}
 L=\int_0^y\dim V_t\,dt,\qquad I_C=2\int_0^y\dim P_t\,dt\,.
\end{equation*}
We impose the numerical condition~$I_C<L+4g-4$ from~\eqref{eq:integrals}. Define~$x,z,a$
by~\eqref{eq:x}. Put~$a_0=\lfloor a\rfloor$. For~$z>0$ choose~$0\ne\sigma\in V_y$. As in
Section~\ref{sec:mixed}, identify~$V_t$ and~$P_t$ with subspaces of~$\C(C)$ by dividing by~$\sigma$
and~$\sigma^2$, respectively. Write~$U$ for the largest space~$V_t$ with~$t>x$ and~$K=\C(U)$.

\begin{proposition}\label{prop:model}
For every weighted system as above with~$z>0$ and~$[\C(C):K]\ge3$, one has~$6L<5g+1$. For every
integer~$n\ge2$ the supremum of~$L$ in genus~$g=3n-2$ is exactly~$(5g+1)/6$. The largest possible limit
superior of~$L/g$ as~$g$ tends to infinity is~$5/6$.
\end{proposition}

\begin{proof}
The upper bound follows from the same rank argument. Indeed~\eqref{eq:intersection} follows from the
degree test in Lemma~\ref{lem:rank} applied to~$V_0\cap K$ after restoring the common differential.
If~$K=\C$ the intersection has dimension one. With~$Q_t=\dim P_t$ and~$Z_t=P_t$ the
inclusions~\eqref{eq:mixed} follow from~\eqref{eq:model}. The proof of Lemma~\ref{lem:small}
for~$g\le6$ uses only these inclusions, the square estimates and~$I_C<L+4g-4$. For~$g\ge7$
use~\eqref{eq:short} if~$x<z$. If~$x\ge z$, the higher-degree case of Proposition~\ref{prop:balance}
uses only the same filtered spaces and rank estimates. Its last numerical application in
Section~\ref{sec:end} therefore gives~$6L<5g+1$ here too.

For the converse take the smooth projective model of
\begin{equation*}
 Y^3=P(X)
\end{equation*}
with~$P\in\C[X]$ squarefree of degree~$3n$. It is a cyclic triple cover of the projective line
since~$P$ is not a cube. It is totally ramified at the~$3n$ roots. At infinity~$Y/X^n$ has three
distinct nonzero limiting values, giving three unramified points. Riemann--Hurwitz gives~$2g-2=-6+6n$.

Let~$D_j=\C[X]_{\le j}$ denote the polynomials of degree at most~$j$ for~$j\ge0$, and put~$D_j=0$
for~$j<0$. After division by~$\sigma=dX/Y^2$, the canonical space is
\begin{equation}\label{eq:cubic}
 V=U\oplus J,\qquad U=D_{2n-2},\qquad J=YD_{n-2}\,.
\end{equation}
Indeed~$Y$ is a parameter at each finite branch point, where~$dX$ vanishes to order two. At
infinity~$\sigma$ has order~$2n-2$, while~$Y\sigma$ has order~$n-2$. The indicated forms are therefore
holomorphic. They are independent since~$1,Y,Y^2$ are independent over~$\C(X)$, and their number
is~$(2n-1)+(n-1)=g$. The ratios include both~$X$ and~$Y$, so the complete system is birational and~$C$
is nonhyperelliptic by the argument of Lemma~\ref{lem:canonical}.

Give~$U$ weight~$y$ and~$J$ weight~$x$ with~$0<x<y\le1$. The last birational threshold is~$x$, and
above it the field is~$K=\C(X)$, with~$\dim U=2n-1=a$. The products after division by~$\sigma^2$ are
\begin{equation*}
 U^2=D_{4n-4},\qquad UJ=YD_{3n-4},\qquad J^2=Y^2D_{2n-4}\,.
\end{equation*}
Each identity follows by multiplying monomials. The sum is direct and has
dimension~$(4n-3)+(3n-3)+(2n-3)=3g-3$, so it exhausts~$W_C$. In the threshold variable
of~\eqref{eq:model} the three summands enter at~$y,(x+y)/2,x$, respectively. In particular
\begin{equation*}
 \dim P_t=
 \begin{cases}
 3g-3 & 0\le t\le x,\\
 2a+g-2 & x<t\le(x+y)/2,\\
 2a-1 & (x+y)/2<t\le y.
 \end{cases}
\end{equation*}
With~$z=y-x$ this gives
\begin{align*}
 L&=gx+az,\qquad I_C=(6g-6)x+(4a+g-3)z,\\
 I_C-L&=(4g-4)y+(g-2)(x-z)\,.
\end{align*}
For~$y=1$ the strict numerical condition is~$x<1/2$. As~$x$ increases to~$1/2$,~$L$ approaches
\mbox{$(g+a)/2=(5g+1)/6$}. This is the supremum for these two blocks. Indeed, substituting
\mbox{$(g-2)(x-z)<(4g-4)(1-y)$} into~$6L=(5g+1)y+(g-1)(x-z)$ gives
\begin{equation*}
 6L<5g+1-\frac{(g-3)(g+2)}{g-2}(1-y)\le 5g+1\,.
\end{equation*}
Even with~$y<1$ we may take~$x=z=y/2$. Then~$I_C-L=(4g-4)y<4g-4$ and~$L=y(5g+1)/6$. Taking~$y=1-1/n$
and letting~$n$ tend to infinity proves the limit assertion.
\end{proof}

\paragraph{All canonical powers.}
We now impose the analogues of~\eqref{eq:allproducts} and~\eqref{eq:allnumerical} simultaneously. Use
the cubic curve and differential in~\eqref{eq:cubic}, with~$x=z=y/2$ and~$0<y<1$. For~$m\ge1$ set
\begin{equation*}
 R_m=\sigma^{-m}H^0(C,\omega_C^{\otimes m}),\qquad
 R_{m,i}=Y^iD_{2m(n-1)-in}\quad(0\le i\le\min\{2,m\}).
\end{equation*}
For~$\alpha\in\mathbb R$ let~$F_m^\alpha\subseteq R_m$ be the span of products of~$m$ elements of the
monomial basis of~\eqref{eq:cubic} with sum of weights at least~$\alpha$. Define the total weight
\begin{equation*}
 J_m=\int_0^\infty\dim F_m^\alpha\,d\alpha.
\end{equation*}
Thus~$J_1=L$. In degree two~$F_2^{2t}=P_t$, so~$J_2=I_C$.

\begin{proposition}\label{prop:all}
For every~$m\ge2$ one has
\begin{equation}\label{eq:graded}
 R_m=\bigoplus_{i=0}^2 R_{m,i},\qquad
 F_m^\alpha=\bigoplus_{\substack{0\le i\le2\\(m-i/2)y\ge\alpha}} R_{m,i}.
\end{equation}
These filtrations satisfy~$F_u^\alpha F_v^\beta\subseteq F_{u+v}^{\alpha+\beta}$ for all positive
degrees~$u,v$ and all real~$\alpha,\beta$. Their total weights satisfy
\begin{equation}\label{eq:weights}
 J_m=L+2m(m-1)(g-1)y
     =L+\binom m2(I_C-L)<L+2m(m-1)(g-1).
\end{equation}
Consequently imposing these product inclusions and degree constraints in every power preserves both the
fixed-genus suprema for~$g=3n-2$ and the asymptotic supremum of Proposition~\ref{prop:model}.
\end{proposition}

\begin{proof}
Products with exactly~$r$ factors in~$J$ and~$m-r$ in~$U$ have weight~$(m-r/2)y$ and span
\begin{equation*}
 Y^rD_{(m-r)(2n-2)+r(n-2)}=Y^rD_{2m(n-1)-rn}.
\end{equation*}
Indeed, every monomial of the indicated degree range is a product of monomials from the factors.
Write~$r=i+3\ell$ with~$0\le i\le2$. Replacing~$Y^{3\ell}$ by~$P(X)^\ell$ puts this space in~$R_{m,i}$
because~$\deg P=3n$. For~$\ell=0$ it fills that summand. For~$\ell>0$ its input weight is lower
by~$3\ell y/2$. The three summands are independent over~$\C$ by independence of~$1,Y,Y^2$ over~$\C(X)$.
Their dimensions sum to
\begin{equation*}
 \sum_{i=0}^2\bigl(2m(n-1)-in+1\bigr)
 =3\bigl(2m(n-1)+1\bigr)-3n=(2m-1)(g-1),
\end{equation*}
since even~$2m(n-1)-2n\ge0$ for~$m,n\ge2$. By Riemann--Roch this is~$\dim R_m$,
proving~\eqref{eq:graded}.

Multiplying representatives as products of degree-one sections proves the inclusion in all pairs of
degrees. In fact, fix any decomposition~$m=m_1+\cdots+m_s$ into positive degrees. For each~$i\le2$
distribute~$i$ factors from~$J$ among the groups of sizes~$m_j$. This is possible since~$m\ge i$.
With~$i_j$ such factors in group~$j$, multiplication of the~$R_{m_j,i_j}$ fills~$R_{m,i}$ at
weight~$(m-i/2)y$. Thus grouping the factors cannot force a larger filtration.

Summing the weights with multiplicity gives
\begin{align*}
 J_m&=y\sum_{i=0}^2(m-i/2)\bigl(2m(n-1)-in+1\bigr)\\
    &=y\left(\frac{5g+1}{6}+2m(m-1)(g-1)\right).
\end{align*}
Now~$L=y(5g+1)/6$ and~$I_C-L=4(g-1)y$, proving~\eqref{eq:weights}. For fixed~$n$, letting~$y$ tend to
one from below gives~$L\to(5g+1)/6$ under all the strict inequalities at once. The single
choice~$y=1-1/n$ works in all degrees and gives~$L/g\to5/6$ as~$n\to\infty$. The upper bound already
follows in degree two.
\end{proof}

\paragraph{A graded algebra of split bundles.}
For rational~$y$, all of these filtrations occur together as Harder--Narasimhan filtrations of vector
bundles with associative multiplication. Choose an integer~$d_0>0$ with~$q=d_0y/4$ integral and set
\begin{equation*}
 \mathcal E_0=\OO_{\PP^1},\qquad
 \mathcal E_m=\bigoplus_{i=0}^{\min\{2,m\}} R_{m,i}\otimes_\C
             \OO_{\PP^1}\bigl((2m-i)q\bigr)\qquad(m\ge1).
\end{equation*}
The summands in each degree are semistable of strictly decreasing slopes. Their partial sums give the
filtration and~$2\deg\mathcal E_m/d_0=J_m$.

Fix~$0\ne\tau\in H^0(\PP^1,\OO_{\PP^1}(3q))$. Multiply the polynomial factors as usual. When the sum of
the two exponents of~$Y$ is at least three, replace~$Y^3$ by~$\tau P(X)$. Indeed the target twist
exceeds the sum of the source twists by~$3q$ exactly in this case, and otherwise the twists add. The
number of replacements in a product is $\lfloor(\sum_j i_j)/3\rfloor$ for input exponents~$i_j$,
independently of the order of multiplication. This gives associativity. After
trivializing~$\OO_{\PP^1}(q)$ at the generic point and choosing a cube root~$c$ of the resulting
scalar~$\tau$ over the algebraic closure, sending the formal~$Y$ to~$cY$ identifies the geometric
generic algebra with the canonical ring. Over a zero of~$\tau$ the fibre algebra has nilpotents. This
construction establishes sharpness for the stated filtration and degree conditions. Whether~$5/6$ is
sharp for the full class of semistable fibrations remains open.

\paragraph{Cyclic triple covers with arbitrary branch weights.}
We turn to families of curves. We first prove the weighted version of the triple-cover inequality
in~\cite[Corollary~3.1]{Xing} and then identify its boundary term for semistable fibrations.

Let~$N=g+2\ge4$ and~$\mathbf w=(w_1,\ldots,w_N)$ with~$w_i\in\{1,2\}$ and~$3\mid\sum_i w_i$. We use
Fedorchuk's morphism of coarse moduli spaces~\cite[Definition~2.10]{Fed}
\begin{equation*}
 \Phi_{\mathbf w,3}:\overline M_{0,N}\longrightarrow\overline M_g.
\end{equation*}
On~$M_{0,N}$ it assigns to the ordered points~$b_i$, in a coordinate in which they are all finite, the
smooth projective model of~$Y^3=\prod_i(X-b_i)^{w_i}$. The point at infinity is unramified, and
Riemann--Hurwitz gives genus~$N-2$. Write~$\psi_i$ for the cotangent class at mark~$i$,
and~$\Delta_{I,I^c}$ for the reduced boundary divisor of a stable split, so both parts have at least
two elements. Put
\begin{equation*}
 w(I)=\sum_{i\in I}w_i,\qquad
 \Delta^{(3)}=\sum_{\{I,I^c\}:\,3\nmid w(I)}\Delta_{I,I^c}.
\end{equation*}
The divisibility test is symmetric. Each unordered stable split occurs at most once.

On~$\overline M_g$ we use the rational classes~$\Lambda_g$ and~$\delta_{\mathrm{sep}}$ whose pullbacks
to the stable curve stack are respectively the first Chern class of the determinant of the Hodge bundle
and the sum of the reduced separating boundary divisors. Thus multiplicities are measured by smoothing
parameters in a family, including at curves with extra automorphisms~\cite[\S4a, p.~464]{CH}.

\begin{proposition}\label{prop:markedcubic}
Let~$B'$ be a smooth connected complex projective curve and~$D'\subset B'$ a finite set
with~$d'=2g(B')-2+|D'|>0$. Let~$p:B'\to\overline M_{0,N}$ carry~$B'\setminus D'$ into~$M_{0,N}$. Then
\begin{equation}\label{eq:markedcubic}
 \frac{2\deg(\Phi_{\mathbf w,3}\circ p)^*\Lambda_g}{d'}
 \le\frac{4(g+2)}9-\frac{4\deg p^*\Delta^{(3)}}{9d'}
 \le\frac{4(g+2)}9.
\end{equation}
\end{proposition}

\begin{proof}
Fedorchuk's pullback formulas~\cite[Proposition~3.1, (3.1)]{Fed} specialize to
\begin{equation}\label{eq:fed}
 \Phi_{\mathbf w,3}^*\Lambda_g=\frac29\left(\sum_{i=1}^N\psi_i-\Delta^{(3)}\right),
 \qquad
 \Phi_{\mathbf w,3}^*\delta_{\mathrm{sep}}=\frac13\Delta^{(3)} .
\end{equation}
Indeed~$\gcd(3,w_i)=1$ and the coefficient subtracted at a split in the Hodge formula
is~$(9-\gcd(3,w(I))^2)/36$. The boundary pulls back under~$p$ to an effective divisor since its image
meets the interior.

The factor~$1/3$ in the second formula can also be seen at a generic split. If~$3\nmid w(I)$, the cover
ramifies at the node on both sides. The two components have genera~$|I|-1$ and~$|I^c|-1$, both
positive, and meet at one separating node. In branch coordinates the covering map
is~$(u,v)\mapsto(u^3,v^3)$, so a smoothing parameter upstairs cubes to the parameter downstairs.
If~$3\mid w(I)$, the components meet in three nodes, none separating. Even a rational component is
stable with these three attachments.

Pull back the universal stable pointed rational curve along~$p$. Ordered stable rational curves have
trivial automorphism groups. Indeed an automorphism fixing the marks fixes every leaf of the dual tree,
hence the tree pointwise, and each component has at least three special points. At each node the
completed local equation is~$uv=t^e$ for a base parameter~$t$ and some~$e\ge1$. In fact the smoothing
parameter is nonzero at the generic point and a unit times~$t^e$ locally~\cite[Tag 0CBX]{Stacks}.
Resolve as in Section~\ref{sec:rank}. The sections~$S_i$ are disjoint and avoid the resolution locus,
so~$\deg p^*\psi_i=-S_i^2$. Each reducible fibre has a tree as dual graph. Subdividing edges during
resolution preserves the leaves. By stability each leaf carries at least two marks. Any connected
subcurve meeting its complement once contains a leaf of the whole tree, as is seen by following edges
away from the attaching node. Lemma~\ref{lem:mark} therefore gives~$\deg p^*\psi_i\le d'$ for
every~$i$. Substitution gives the exact difference
\begin{equation*}
 \frac{4N}{9}-\frac{2\deg(\Phi_{\mathbf w,3}\circ p)^*\Lambda_g}{d'}
 =\frac{4}{9d'}\left(\deg p^*\Delta^{(3)}
       +\sum_{i=1}^N(d'-\deg p^*\psi_i)\right).
\end{equation*}
All terms in parentheses are nonnegative. This proves~\eqref{eq:markedcubic} since~$N=g+2$, and the
bound~$4N/9$ is attained exactly when~$p^*\Delta^{(3)}=0$ and~$\deg p^*\psi_i=d'$ for every~$i$.
\end{proof}

\begin{proof}[Proof of the inequalities in Theorem~\ref{thm:triple}]
\emph{The classes on the original base.}
Let~$\mu:B\to\overline M_g$ classify the stabilization of~$f$. With our node convention the identities
in~\cite[\S3.2]{Xing} take the form
\begin{equation}\label{eq:stabledegrees}
 \deg\mu^*\Lambda_g=\lambda,\qquad \deg\mu^*\delta_{\mathrm{sep}}=s_f .
\end{equation}
The contraction~$c:X\to X^{\mathrm{st}}$ to the stable family exists by~\cite[Tag 0E8A]{Stacks},
with~$c_*\OO_X=\OO_{X^{\mathrm{st}}}$ and~$R^1c_*\OO_X=0$. Leray and relative duality identify the
Hodge bundles. For the boundary, a stable node with completed equation~$uv=t^e$ contributes~$e$ if it
separates and zero otherwise. Indeed, a local equation for the separating divisor on the family is the
product of the smoothing parameters of all its separating nodes~\cite[\S4a]{CH}. Resolving this node
inserts~$e-1$ rational curves as in Section~\ref{sec:rank}. The resulting regular model is relatively
minimal. The relative dualizing bundle has positive degree on the original stable components and degree
zero on the inserted components by crepancy. Uniqueness of the minimal regular model~\cite[Tag
0C6B]{Stacks} identifies it with~$X$. Subdivision of a separating edge gives~$e$ separating edges,
whereas subdivision of a nonseparating edge gives none. This proves~\eqref{eq:stabledegrees}.

\emph{Ordering the branch data.}
Put~$U=B\setminus D$ and choose a generator of the geometric generic deck group of the given cover. The
relative automorphism space of the smooth family over~$U$ is finite and unramified over~$U$. Indeed it
is a pullback of the diagonal of the proper Deligne--Mumford stack of stable curves~\cite[Tag
0E9C]{Stacks}. This diagonal is proper and unramified, hence finite. Take the reduced closure of the
image of the chosen geometric point in this automorphism space. It is integral and finite over~$U$, and
flat by torsion-freeness over the smooth curve. It is therefore finite \'etale. This argument allows
the automorphism group to grow on special smooth fibres.

Over this cover the tautological automorphism has order three on every fibre. Equality of two sections
of a separated unramified morphism is both open and closed, which applies to the automorphism and its
cube compared with the identity. At a fixed point the derivative on the fibre is a primitive cube root
of unity, by finite-order linearization. In a relative coordinate~$v$ the action is~$v\mapsto\zeta^jv$,
where~$\zeta$ is a fixed primitive cube root and~$j=1$ or~$2$. Such a coordinate is obtained by
projecting a local parameter onto its character by averaging. The fixed locus is thus \'etale and
proper over the base, of degree~$N=g+2$ by Riemann--Hurwitz. Locally the quotient map at a branch point
is~$v\mapsto v^3$. The quotient is smooth over the base and its fibres have genus zero by the same
formula.

After a further connected finite \'etale cover we may order the fixed points, hence the branch points.
Denote the composite by~$U'\to U$, its degree by~$\ell_0$, and its extension to smooth projective
curves by~$\rho:B'\to B$. For~$D'=B'\setminus U'$ we have~$d'=\ell_0d$. The ordered rational quotient
defines a morphism~$U'\to M_{0,N}$, which extends uniquely to~$p:B'\to\overline M_{0,N}$ by properness
and separatedness~\cite[Theorem~2.7]{Knudsen}.

\emph{Comparison of the two moduli maps.}
Over the geometric generic point choose a coordinate~$X$ on the quotient in which all branch points are
finite. The generator acts on the cubic extension as a nonidentity linear operator over~$k(X)$ whose
cube is the identity. It is diagonalizable, so choose a nonzero eigenfunction~$Y$ for a nontrivial
character. Then~$Y\notin k(X)$ generates the degree-three extension and~$Y^3\in k(X)$. The orders of
this rational function modulo three are~$w_i\in\{1,2\}$ at the branch points and zero elsewhere. Their
sum is zero modulo three. Dividing by~$\prod_i(X-b_i)^{w_i}$ leaves a rational function with divisor
divisible by three, hence a cube over the algebraically closed field
since~$\operatorname{Pic}^0(\PP^1)=0$. Rescaling~$Y$ gives the equation defining~$\Phi_{\mathbf w,3}$.
Thus~$\mu\circ\rho=\Phi_{\mathbf w,3}\circ p$ at the geometric generic point and hence everywhere by
separatedness.

By~\eqref{eq:stabledegrees} and~\eqref{eq:fed} we conclude that
\begin{equation*}
 \deg(\Phi_{\mathbf w,3}\circ p)^*\Lambda_g=\ell_0\lambda,\qquad
 \deg p^*\Delta^{(3)}=3\ell_0s_f.
\end{equation*}
Equivalently the Hodge pullback formula reads
\begin{equation}\label{eq:psiexact}
 9\lambda+6s_f=\frac{2}{\ell_0}\sum_{i=1}^N\deg p^*\psi_i\le2Nd,
\end{equation}
using the cotangent bounds proved in Proposition~\ref{prop:markedcubic}. This proves~\eqref{eq:triple},
with equality precisely when~$\deg p^*\psi_i=d'$ for all~$i$.
\end{proof}

The ordered branch sections thus impose a restriction absent from the filtered canonical rings of
Propositions~\ref{prop:model} and~\ref{prop:all}. We next construct fibrations for which all the
cotangent bounds are equalities.

\section{Equality for cyclic triple covers}\label{sec:equality}

Fix an integer~$m\ge2$ and write~$\mu_m=\{\zeta\in\C:\zeta^m=1\}$ and~$D_m=\{0,\infty\}\cup\mu_m$.
Choose an ordering of~$\mu_m$. On the projective line with coordinate~$Z$ take the two ordered sets of
marks
\begin{equation*}
 Z=\zeta,\qquad Z=t\zeta\qquad(\zeta\in\mu_m),\qquad t\in\PP^1_t\setminus D_m.
\end{equation*}
For odd~$m\ge3$ these marks occur in the double covers of~\cite[Example~4.1]{Xing} before base change.
We will use cyclic triple covers with weights~$(1,2)$ or~$(1,1)$ on the two sets. With~$q=Z^m$ the
smooth curves are also abelian covers of the~$q$-line branched over~$0,\infty,1,t^m$, of the type
considered by Wright~\cite[\S4, (4.0.1) of the preprint]{Wright}. Indeed we adjoin an~$m$-th root
of~$q$ and a cube root of~$(q-1)(q-t^m)^j$ for~$j=2$ or~$1$, respectively. For~$j=1$ we require~$3\mid
m$. To write both equations with a common exponent~$n=\operatorname{lcm}(m,3)$, raise their right sides
to powers~$n/m$ and~$n/3$ and take the component defined by the original roots.

Each cubic cover of the~$Z$-line is connected, since the radicand has simple zeros. It is totally
ramified at the~$2m$ marks and unramified elsewhere, including infinity since~$3\mid (1+j)m$.
Thus~$2g-2=-6+4m$ by Riemann--Hurwitz. Fix~$\zeta\in\mu_m\setminus\{1\}$. The cross-ratio
\begin{equation*}
 \frac{(1-t)(\zeta-\zeta t)}{(1-\zeta t)(\zeta-t)}
\end{equation*}
varies with~$t$. A fixed curve of genus at least two has only finitely many automorphisms, hence only
finitely many subgroups of order three and orderings of the branch points of their quotients. Thus the
smooth fibres vary in moduli, also after finite surjective base change.

\paragraph{The pointed rational family.}
Blow up~$\PP^1_Z\times\PP^1_t$ at~$(0,0)$ and~$(\infty,\infty)$ and at the~$m^2$
points~$(\zeta,\zeta/\xi)$ for~$\zeta,\xi\in\mu_m$. Denote the resulting surface by~$S$, the sum of the
first two exceptional curves by~$F_0$ and the sum of the other exceptional curves by~$P$. Write~$(a,b)$
for the pullback of the class of~$\OO(a,b)$ in the indicated order, and~$A,B_1$ for the sums of the
strict transforms of the constant and moving sections. All tangent directions at each collision are
distinct. Thus the sections are disjoint, avoid the nodes and satisfy
\begin{equation}\label{eq:branchclass}
 A\sim(m,0)-P,\qquad B_1\sim(m,m)-P-mF_0.
\end{equation}
Over~$0,\infty$ there are two components with~$m$ marks each. Over each point of~$\mu_m$ an unmarked
central component meets~$m$ tails with two marks each. Only for~$m=2$ is the centre unstable, and
contracting it does not affect any section.

A constant section starts with square zero and passes through~$m$ blowup centres. A moving section
starts with square two and passes through~$m+2$. The stable marked map~$p_m:\PP^1_t\to\overline
M_{0,2m}$ therefore satisfies
\begin{equation*}
 \deg p_m^*\psi_i=m=\deg\Omega^1_{\PP^1_t}(\log D_m)\qquad(1\le i\le2m).
\end{equation*}
Suppose a base change~$\rho:B\to\PP^1_t$ of degree~$a$ is unramified off~$D_m$ and the resulting cubic
fibration is semistable with singular set exactly~$\rho^{-1}(D_m)$. Then~$d=am$ by Riemann--Hurwitz.
The ordered quotient map is~$p_m\circ\rho$ by agreement on the smooth locus. All its cotangent degrees
are~$d$, so~\eqref{eq:psiexact} with~$\ell_0=1$ gives
\begin{equation}\label{eq:equality}
 9\lambda+6s_f=4md.
\end{equation}

\begin{proposition}\label{prop:mixedfamily}
Let~$e=3/\gcd(3,m)$. The smooth projective curve over~$\C(r)$ with equation
\begin{equation}\label{eq:cubicfamily}
 Y^3=(Z^m-1)(Z^m-t^m)^2,\qquad t=r^e,
\end{equation}
has a relatively minimal semistable model over~$\PP^1_r$ with~$g=2m-2$ and
\begin{equation*}
 (d,s_f,\lambda,L_f)=
 \begin{cases}
 (m,0,4m^2/9,8m/9)& 3\mid m,\\
 (3m,2,4(m^2-1)/3,8(m^2-1)/(9m))& 3\nmid m.
 \end{cases}
\end{equation*}
\end{proposition}

\begin{proof}
Normalize the pullback of~$S$ to~$\PP^1_r$ in the function field of~\eqref{eq:cubicfamily}. This gives
a projective surface, flat over the base by torsion-freeness. We check regularity and the fibres. In
local analytic equations we absorb units by taking cube roots. At a smooth point of a horizontal branch
divisor with local equation~$h=0$, after removing cube factors the equation is~$z^3=h^i$ with~$i=1$
or~$2$. Normalization gives~$h=u^3$,~$z=u^i$, smooth over the base.

If~$3\mid m$, the weighted branch class on~$S$ is
\begin{equation*}
 A+2B_1\sim(3m,2m)-3P-2mF_0.
\end{equation*}
Indeed the homogenized product in~\eqref{eq:cubicfamily} has bidegree~$(3m,2m)$, and the exceptional
factors have the displayed multiplicities. Put~$M=(m,2m/3)-P-(2m/3)F_0$. Removing the exceptional cubes
gives a section of~$\OO_S(3M)$ with divisor~$A+2B_1$. Taking its cube root in~$\OO_S(M)$ and
normalizing gives the cover. It is \'etale off the marks, in particular at every node.

For either value of~$e$, over~$t\in\mu_m$ the base change is unramified and each pair collision has
multiplicity three in the branch divisor before removing cubes. More explicitly, in
coordinates~$h=Z^m-1$ and~$\tau=t^m-1$ the equation is~$Y^3=h(h-\tau)^2$. The blowup charts~$h=\tau a$
and~$\tau=hb$ give
\begin{equation*}
 (Y/\tau)^3=a(a-1)^2,\qquad (Y/h)^3=(1-b)^2.
\end{equation*}
Away from these charts the fibre has no further branch points. The central component has three disjoint
lifts, since it is rational and its cover is unramified. Each tail lifts to one rational curve branched
at its two marks and meeting each central lift once. Thus the dual graph is the complete bipartite
graph~$K_{3,m}$. Every edge lies on a cycle. For~$m=2$ the three bivalent rational components have
self-intersection~$-2$.

Over~$t=0$ the target near the attachment has equation~$ZW=r^e$ with~$W=t/Z$. The right side
of~\eqref{eq:cubicfamily} there is
\begin{equation*}
 Z^{2m}(Z^m-1)(1-W^m)^2.
\end{equation*}
Away from the attachment on the exceptional component use~$Z=tV$ and divide~$Y$ by~$r^{2em/3}$. This
removes the vertical factor and leaves the~$m$ marked branch points. On the other component away from
the attachment the same horizontal description holds. The calculation at infinity is identical under
\begin{equation*}
 (Z,r,Y)\longmapsto (Z^{-1},r^{-1},-Y/(Z^m r^{2em/3})),
\end{equation*}
which preserves the equation. If~$e=1$, each component has a connected lift of genus~$m-2$ branched
at~$m$ marks, and the two lifts meet at three nodes.

If~$e=3$, remove the unit and the largest cube power of~$Z$ at the attachment to obtain~$H^3=Z^j$,
where~$j\in\{1,2\}$ is the residue of~$2m$ modulo three. Put~$u=H$ for~$j=1$ and~$u=H^2/Z$ for~$j=2$,
and put~$v=r/u$. Then
\begin{equation*}
 Z=u^3,\qquad W=v^3,\qquad uv=r,\qquad H=u^j.
\end{equation*}
These integral elements give a finite birational chart with regular total space, hence the
normalization. The two lifts are branched also at the node and have genus~$m-1$. They meet at just one
separating node.

All fibres are reduced and nodal. Every rational component meets the rest at least twice, so the model
is relatively minimal, and it is stable for~$m\ge3$. The singular values are precisely the preimages
of~$D_m$. Thus~$d=em$ and~$s_f=0$ or~$2$ according as~$e=1$ or~$3$. The remaining claims follow
from~\eqref{eq:equality}.
\end{proof}

For~$m=2$ this is the genus-two fibration of~\cite[Example~4.1]{Xing}. Indeed on
\begin{equation*}
 y^2=(x^3-1)(x^3-r^6)
\end{equation*}
put~$Z=y/(x^3-1)$ and~$Y=(Z^2-r^6)/x$. Then~$x^3=(Z^2-r^6)/(Z^2-1)$, giving~\eqref{eq:cubicfamily}.
Conversely~$x=(Z^2-r^6)/Y$ and~$y=Z(x^3-1)$. The automorphism~$x\mapsto\zeta_3x$ fixing~$y$, for a
primitive cube root~$\zeta_3$, acts by~$Y\mapsto\zeta_3^{-1}Y$. The calculation above
recovers~$d=6$,~$\lambda=4$ and~$s_f=2$, so~$9\lambda+6s_f=48$.

\paragraph{The Hodge bundle at maximum speed.}
For~$3\mid m$ one can also read off the slopes of~\eqref{eq:cubicfamily}. In fact, on~$\PP^1_t$,
\begin{equation}\label{eq:splitting}
 E\simeq\bigoplus_{i=1}^{m-1}
 \OO_{\PP^1}\bigl(\min\{i,m-i,m/3\}\bigr)^{\oplus2}.
\end{equation}
To see this, write~$\pi:X\to S$ for the normalized cover and retain~$M$ from the proof of
Proposition~\ref{prop:mixedfamily}. The local normalization above gives
\begin{equation*}
 \pi_*\OO_X=\OO_S\oplus\OO_S(-M)\oplus\OO_S(-2M+B_1).
\end{equation*}
In a local trivialization with root coordinate~$z$ the generators are~$1,z,z^2/b$, where~$b$ cuts
out~$B_1$. Thus~$\pi$ is finite flat. Finite duality gives
\begin{equation*}
 \pi_*\omega_f\simeq(\pi_*\OO_X)^\vee\otimes\omega_{S/\PP^1_t}.
\end{equation*}
The two nontrivial summands therefore contribute to~$E$ the direct images under~$S\to\PP^1_t$ of the
line bundles of classes
\begin{equation*}
 (m-2,c)-(c-1)F_0,\qquad c=2m/3,\ m/3.
\end{equation*}
Indeed~$K_{S/\PP^1_t}\sim(-2,0)+P+F_0$, and the invariant summand has no sections on the general
rational fibre. For each~$c$, the coefficients of~$Z^{i-1}$ in fibre polynomials of degree at
most~$m-2$ are local sections of~$\OO_{\PP^1_t}(c)$. Vanishing to order~$c-1$ at both blowup centres
defining~$F_0$ imposes orders at least~$(c-i)_+$ and~$(c-m+i)_+$ at zero and infinity, respectively.
These conditions are independent for distinct monomials, by the two point ideals in the
coordinates~$(Z,t)$ and~$(1/Z,1/t)$. Thus each coefficient contributes a line of degree
\begin{equation*}
 c-(c-i)_+-(c-m+i)_+=\min\{i,m-i,m/3\},
\end{equation*}
which proves~\eqref{eq:splitting}. For~$m=3k$, summing in each of the two eigenspaces gives
\begin{equation*}
 2\sum_{i=1}^{k-1}i+k(k+1)=2k^2,\qquad\text{hence}\qquad \lambda=4k^2=4m^2/9.
\end{equation*} In particular~$2\mu_1/d=2/3$ in these families, whereas the largest normalized
weight~$y$ tends to one in the filtered examples of Proposition~\ref{prop:all}.

\begin{proposition}\label{prop:sameweights}
Suppose~$3\mid m$. Let~$B$ be the smooth projective model of~$w^3=t^m-1$. Over~$B$ the equation
\begin{equation}\label{eq:allone}
 Y^3=(Z^m-1)(Z^m-t^m)
\end{equation}
gives a stable fibration with smooth total space and
\begin{equation*}
 g=2m-2,\qquad d=3m,\qquad s_f=m^2,\qquad\lambda=2m^2/3.
\end{equation*}
\end{proposition}

\begin{proof}
The connected cover~$B\to\PP^1_t$ has degree three. It is totally ramified at the~$m$ roots of unity
and unramified elsewhere since~$3\mid m$. Removing the exceptional cubes at~$0,\infty$ from the
homogenization of~\eqref{eq:allone} gives a section with divisor
\begin{equation*}
 A+B_1+2P\sim3\bigl((2m/3,m/3)-(m/3)F_0\bigr)
\end{equation*}
by~\eqref{eq:branchclass}. Pull the cubic cover back to~$B$ and normalize. Over~$0,\infty$ the two
components again have connected lifts of genus~$m-2$ meeting in three nodes.

At each of the~$m$ nodes over a point of~$\mu_m$, take coordinates~$a,b$ with~$a=0$ on the tail and a
parameter~$\tau$ on~$B$. Up to units the target and the cubic equation are
\begin{equation*}
 ab=\tau^3,\qquad z^3=a^2.
\end{equation*}
Taking~$u=a/z$ and~$v=\tau/u$ gives~$a=u^3$,~$b=v^3$,~$z=u^2$ and~$uv=\tau$. As before this is the
regular normalization. On the complementary chart take~$\tau=w$, so~$t^m-1=\tau^3$, and
put~$Z^m-1=\tau^3 c$. The equation becomes~$(Y/\tau^2)^3=c(c-1)$, with just two disjoint horizontal
branch sections. Thus the normalization is a smooth projective surface, flat over~$B$ with reduced
nodal fibres.

The central component now has one connected lift branched at the~$m$ nodes, of genus~$m-2$. Each tail
lifts to an elliptic curve branched at the two marks and the attachment. All~$m$ nodes separate. There
are~$m$ such fibres, and the fibres above~$0,\infty$ contribute no separating nodes. Thus~$s_f=m^2$ and
the singular set is exactly the preimage of~$D_m$. The fibres are stable and~\eqref{eq:equality} gives
the stated Hodge degree.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:triple}]
In Proposition~\ref{prop:mixedfamily} take~$m=3k$,~$k\ge1$. We obtain
\begin{equation*}
 g=6k-2,\qquad L_f=\frac{8m}9=\frac{4(g+2)}9,\qquad
 \frac{L_f}{g}=\frac{4m}{9(m-1)}\longrightarrow\frac49.
\end{equation*}
By~\eqref{eq:triple} this is the maximum speed in each of these genera. For any sequence in this class
with~$g\to\infty$, the same inequality gives~$L_f/g\le4/9+8/(9g)$. Hence~$4/9$ is the largest possible
limit superior.

For an arbitrary even genus~$g\ge2$ set~$m=(g+2)/2$. If~$3\nmid m$ use
Proposition~\ref{prop:mixedfamily}, and if~$3\mid m$ use Proposition~\ref{prop:sameweights}. In both
cases~$s_f>0$ and~$9\lambda+6s_f=2(g+2)d$, proving the optimality of the node coefficient.
\end{proof}

The table compares Propositions~\ref{prop:mixedfamily} and~\ref{prop:sameweights} for the first four
multiples of three. The invariants refer to the base of each proposition. Over the common smooth locus
after base change the marked configurations agree, but the weights determine which attachments separate.
\begin{equation*}
\begin{array}{cc|cccc|cccc}
 &&\multicolumn{4}{c|}{\text{Weights }(1,2)}&\multicolumn{4}{c}{\text{Weights }(1,1)}\\
 m&g & d&s_f&\lambda&L_f & d&s_f&\lambda&L_f\\ \hline
 3&4   &3&0&4&8/3   &9&9&6&4/3\\
 6&10  &6&0&16&16/3 &18&36&24&8/3\\
 9&16  &9&0&36&8    &27&81&54&4\\
 12&22 &12&0&64&32/3&36&144&96&16/3
\end{array}
\end{equation*}

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify
calculations, and draft and revise the manuscript. The author takes full responsibility for the content
of this paper.

\clearpage
\begingroup
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\end{document}